\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=27mm,right=27mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\XeTeXversion
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{11}{11}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\DeclareMathSizes{7}{7}{6}{6}
\DeclareMathSizes{6}{6}{6}{6}
\DeclareMathSizes{9}{9}{7}{6}
\DeclareMathSizes{10}{10}{8}{6}
\fi
\ifdefined\XeTeXversion\else\usepackage{microtype}\fi
\usepackage{booktabs,xcolor}
\definecolor{ink}{RGB}{18,57,81}
\definecolor{lake}{RGB}{0,99,102}
\usepackage{hyperref}
\hypersetup{pdfstartpage={},colorlinks=true,linkcolor=ink,citecolor=lake,urlcolor=lake,bookmarksnumbered=true,
pdftitle={Four-cycles just below the size of a projective plane},
pdfauthor={Yeongjun Kim},
pdfsubject={Extremal graphs without four-cycles, stability and supersaturation},
pdfkeywords={Four-cycle, Turán number, polarity graph, projective plane, stability, supersaturation}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\numberwithin{equation}{section}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\cM}{\mathcal M}
\newcommand{\headingshort}{Four-cycles just below the size of a projective plane}
\makeatletter
\def\ps@review{\def\@oddhead{\color{ink}\small\itshape\headingshort\hfil\normalfont\small Yeongjun Kim}
\let\@evenhead\@oddhead\def\@oddfoot{\hfil\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\allowdisplaybreaks[2]
\newcommand{\proofheading}[1]{\par\noindent\textit{#1}\enspace\ignorespaces}
\AddToHook{env/proof/begin}{\let\paragraph\proofheading}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Four-cycles just below\\[2pt] the size of a projective plane}\\[10pt]
{\large Yeongjun Kim}\\[3pt]
{\small Department of Mathematics Education, Seoul National University}\\[2pt]
{\small \href{https://orcid.org/0000-0001-8809-2154}{ORCID 0000-0001-8809-2154}}\\[3pt]
{\small January 2027}
\end{center}
\begin{abstract}
Let $q$ be a large power of two and let $N=q^2+q+1$. Deleting an
absolute point from a polarity graph of order $q$ with $q+1$ absolute
points gives a four-cycle-free graph with the largest possible number of
edges on $N-1$ vertices. Sun proved that a four-cycle-free graph on $N-1$
vertices with $b$ fewer edges is still contained in a polarity graph when
$b$ is at most a small multiple of $q^{1/4}$, and asked how large $b$ can
be. We show that the answer is $q-4$. On $N-r$ vertices, for
$2\le r\le 6$, the corresponding answer is $q-5$. For every fixed
$r\ge1$ and every power of two $q$ that is large in terms of $r$ we also
prove
\[
 \operatorname{ex}(N-r,C_4)=\tfrac12q(q+1)^2-r(q+1)+s_r(q),
\]
where $s_r(q)$ is the largest total number of absolute points and
internal edges in a set of $r$ points of a polarity graph of order $q$
with $q+1$ absolute points. The extremal graphs are exactly these polarity
graphs with an optimal set of $r$ points deleted. This confirms a
conjecture of McCuaig for these numbers of vertices. Finally, there is an
absolute constant $c>0$ such that, for $1\le t\le cq$, a graph with $t$
edges more than the extremal number contains at least $t(q-1)$ four-cycles
on $N-1$ vertices and at least $t(q-1)-1$ on $N-2$ vertices. Both bounds
are attained. The four-cycle that is missing on $N-2$ vertices comes from
new edges at a single vertex, the common neighbour of all absolute points.
We first place all but a bounded number of vertices in a regular
incidence matrix. A count of its diagonal entries reduces the sharp
stability problem to a local one. We bound the number of edges gained
by reattaching one vertex after a few points have been deleted.
\end{abstract}
{\small\noindent\textbf{Keywords.} Four-cycle, Tur\'an number, polarity
graph, projective plane, stability, supersaturation.\par
\par}

\section{Two questions below the plane}\label{sec:intro}

How many edges can a four-cycle-free graph lose before we can no
longer recognize a projective plane containing it? In the other
direction, how many four-cycles are forced by a few edges above
the maximum? We ask both questions when the number of vertices
falls just short of the number of points in a plane.

All graphs are finite, simple and undirected. We use $\one_P$ for the indicator of a condition $P$. The \emph{Tur\'an number} $\ex(n,C_4)$ is the
largest number of edges in a graph on $n$ vertices without a four-cycle.
For an integer $q\ge2$ put
\begin{equation}\label{eq:notation}
 k=q+1,\qquad N=q^2+q+1,\qquad E=\tfrac12q(q+1)^2 .
\end{equation}
A projective plane of order $q$ with a polarity has a symmetric incidence
matrix. Clearing the diagonal of this matrix gives the adjacency matrix
of a \emph{polarity graph} of order $q$ \cite{ers,brown}. It has $N$ vertices. A
\emph{common position} of two rows is a column in which both rows have a one. Two
different rows of the incidence matrix have exactly one common position,
and so the graph has no four-cycle. The points with a one on the diagonal are
the \emph{absolute points}. They have degree $q$, and all other points
have degree $q+1$. A polarity graph with exactly $q+1$ absolute points
therefore has $E$ edges. For prime powers $q\ge15$ the maximum on
$N$ vertices is $E$ by F\"uredi's theorems \cite{f83,f96}. For the
classification of the extremal graphs as precisely these polarity
graphs, see \cite[Section~1]{tt} and \cite[Theorem~1.1]{hmy1}.

Delete an absolute point. We are left with $N-1$ vertices and $E-q$
edges. Lazebnik asked in 2003 whether this graph is still extremal (see
the introduction of \cite{fknw}). Firke, Kosek, Nash and Williford proved
that it is for even $q$ \cite[Theorem~1]{fknw}. Sun then looked at graphs
with fewer edges. For even $q\ge10$ Sun showed that every four-cycle-free graph with
$N-1$ vertices and $E-q$ edges arises in this way, and that one with
$E-q-b$ edges is still contained in a polarity graph when
\[
  q\ge16\max\{2b+6,\,4b+1\}^4
\]
\cite[Theorems~1.4 and~1.5]{sun}. This allows $b$ up to about
$q^{1/4}/8$. For $b\le q-2$ there is at most one polarity graph that can
contain the given graph \cite[Proposition~2.7]{sun}, but for $b$ beyond
the order of $q^{1/4}$ it was not known whether there is any. Sun asked
how large $b$ may be \cite[Question~12.3]{sun}. We show that the answer
is $q-4$ for every large power of two. In the proof of
\cite[Theorem~1.5]{sun}, the bound on $b$ allows a completion from
many vertices of full degree (Theorem~B.3 there) or the reinsertion
of a vertex (Lemma~6.7 there). We allow a linear deficit by first
placing most of the graph in a regular matrix that need not come
from a plane. The obstruction that remains can be seen on a triangle.

\paragraph{One triangle is enough.}
The following example shows that $q-4$ cannot be replaced by $q-3$. Let
$Q$ be a polarity graph of even order $q\ge10$ with $q+1$ absolute points.
The absolute points are the neighbours of a single point $o$, the
\emph{nucleus} of the polarity. We call the points other than $o$ and the
absolute points \emph{ordinary}. Every ordinary point $x$ has exactly one
absolute neighbour, which we denote by $a_x$, and every edge between
ordinary points lies in exactly one triangle (Lemma~\ref{lem:nucleus}). Take a triangle
$x_1x_2x_3$ of ordinary points and write $a_i=a_{x_i}$. These three
absolute points are distinct, since two vertices of the triangle already
have the third as a common neighbour.

Delete $o$ and one absolute point other than $a_1,a_2,a_3$. Delete the
three edges of the triangle. Then join a new vertex $p$ to the six points
$x_1,x_2,x_3,a_1,a_2,a_3$, as in Figure~\ref{fig:triangle}. No four-cycle
appears. The only common neighbour of $a_i$ and $a_j$ was $o$. That of
$x_i$ and $x_j$ was the third vertex of the triangle. For $i\ne j$ that
of $x_i$ and $a_j$ was $x_j$, and $x_i$ and $a_i$ never had one. So each
pair of neighbours of $p$ either lost its common neighbour or had none.
The new graph has $N-1$ vertices and $E-2q+3$ edges, which is $q-3$ fewer
than $E-q$. It is not contained in any polarity graph of order $q$
(Lemma~\ref{lem:triangle}).

\begin{figure}[!ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(260,134)
\qbezier[18](110,122)(70,106)(30,90)
\qbezier[10](110,122)(110,106)(110,90)
\qbezier[18](110,122)(150,106)(190,90)
\qbezier[26](110,122)(172,106)(234,90)
\qbezier[16](50,46)(80,55)(110,64)
\qbezier[16](110,64)(140,55)(170,46)
\qbezier[26](50,46)(110,46)(170,46)
\qbezier(30,90)(40,68)(50,46)
\qbezier(110,90)(110,77)(110,64)
\qbezier(190,90)(180,68)(170,46)
{\linethickness{1.2pt}
\qbezier(110,6)(70,48)(30,90)
\qbezier(110,6)(142,50)(110,90)
\qbezier(110,6)(150,48)(190,90)
\qbezier(110,6)(80,26)(50,46)
\qbezier(110,6)(110,35)(110,64)
\qbezier(110,6)(140,26)(170,46)}
\put(110,122){\circle{5}}\put(234,90){\circle{5}}
\put(30,90){\circle*{4}}\put(110,90){\circle*{4}}\put(190,90){\circle*{4}}
\put(50,46){\circle*{4}}\put(110,64){\circle*{4}}\put(170,46){\circle*{4}}
\put(110,6){\circle*{5}}
\put(110,131){\makebox(0,0){$o$}}
\put(20,94){\makebox(0,0){$a_1$}}
\put(99,94){\makebox(0,0){$a_2$}}
\put(201,94){\makebox(0,0){$a_3$}}
\put(244,94){\makebox(0,0){$a$}}
\put(40,42){\makebox(0,0){$x_1$}}
\put(99,69){\makebox(0,0){$x_2$}}
\put(181,42){\makebox(0,0){$x_3$}}
\put(121,3){\makebox(0,0){$p$}}
\end{picture}
\caption{The open points $o,a$ and the dotted edges are deleted. The new
vertex $p$ is joined to a triangle and to the absolute neighbours of its
vertices.}
\label{fig:triangle}
\end{figure}

We now state the result. We say that a graph on $N-r$ vertices
\emph{has a host} if it is isomorphic to a subgraph of a polarity graph
of order $q$. The plane need not be Desarguesian, and the polarity may
have any number of absolute points.

\begin{theorem}[Sharp thresholds for up to six deleted points]
\label{thm:sharp}
Let $1\le r\le6$, let $q$ be a sufficiently large power of two, and let $N$ and $E$ be as in \eqref{eq:notation}. Then
\[
 \ex(N-1,C_4)=E-q,\qquad
 \ex(N-r,C_4)=E-rq+r-2\quad(2\le r\le6).
\]
The largest number of edges in a $C_4$-free graph on $N-r$ vertices that is not isomorphic to
a subgraph of a polarity graph of order $q$ is
\begin{equation}\label{eq:hostless}
 L_r=E-(r+1)q+r+2 .
\end{equation}
Consequently, for an integer $b\ge0$, every $C_4$-free graph on $N-r$
vertices with at least $\ex(N-r,C_4)-b$ edges has a host if and only if
\[
 b\le q-4\quad(r=1),\qquad\qquad b\le q-5\quad(2\le r\le6).
\]
\end{theorem}

The case $r=1$ answers Question~12.3 of \cite{sun} for all sufficiently
large powers of two. In Table~\ref{tab:thresholds}, $s_r$ denotes
the largest number of absolute points plus internal edges in a set
of $r$ deleted points, as in \eqref{eq:saving}.

\begin{table}[!ht]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}crlll@{}}
\toprule
$r$ & $s_r$ & $\ex(N-r,C_4)$ & $L_r$ & largest $b$\\
\midrule
$0$ & $0$  & $E$       & $E-q+2$  & $q-3$\\
$1$ & $1$  & $E-q$     & $E-2q+3$ & $q-4$\\
$2$ & $2$  & $E-2q$    & $E-3q+4$ & $q-5$\\
$3$ & $4$  & $E-3q+1$  & $E-4q+5$ & $q-5$\\
$4$ & $6$  & $E-4q+2$  & $E-5q+6$ & $q-5$\\
$5$ & $8$  & $E-5q+3$  & $E-6q+7$ & $q-5$\\
$6$ & $10$ & $E-6q+4$  & $E-7q+8$ & $q-5$\\
\bottomrule
\end{tabular}
\caption{The numbers in Theorem~\ref{thm:sharp}. The row $r=0$ is proved
in \cite[Theorem~1.4]{onevertex}. The second column is the saving defined in
\eqref{eq:saving}.}
\label{tab:thresholds}
\end{table}

\paragraph{Where the change comes from.}
In Table~\ref{tab:thresholds} the formula for $L_r$ is the same in every
row. The changes in the last column come from the extremal graphs. Let
$Q$ be a polarity graph with $q+1$ absolute points, let $A_Q$ be the set
of its absolute points, and let $U$ be a set of $r$ points. Deleting $U$
leaves $E-r(q+1)+\sigma_Q(U)$ edges, where
\[
 \sigma_Q(U)=|U\cap A_Q|+e_Q(U)
\]
and $e_Q(U)$ is the number of edges with both ends in $U$. We call
$\sigma_Q(U)$ the \emph{saving} of $U$. The nucleus together with $i$
absolute points saves $2i$. From $r=3$ to $r=6$ this is the best choice,
and the saving is $2r-2$. For $r=1$ we save $1$ by deleting an absolute
point, and for $r=2$ we save $2$. To obtain a graph without a host on
$N-r$ vertices we delete the nucleus and $r$ absolute points, and then
gain three edges at a triangle as above. Here the saving is $2r$ for every
$r$. Subtracting, we find that the largest admissible $b$ is
$q-3-(2r-s_r)$, where $s_r$ is the largest saving of $r$ points. The
difference $2r-s_r$ is $0$, then $1$, and then $2$ in all remaining rows.

Our second theorem concerns an arbitrary fixed number of deletions. Put
\begin{equation}\label{eq:saving}
 s_r(q)=\max_{Q,\,U}\bigl(|U\cap A_Q|+e_Q(U)\bigr),
\end{equation}
where $Q$ runs over the polarity graphs of order $q$ with exactly $q+1$
absolute points and $U$ over the sets of $r$ points of $Q$.

\begin{theorem}[Every fixed number of deletions]\label{thm:fixed}
Fix an integer $r\ge1$. For every power of two $q$ that is sufficiently large in terms of $r$,
\[
 \ex(N-r,C_4)=E-r(q+1)+s_r(q),
\]
where $N$ and $E$ are as in \eqref{eq:notation}. The extremal graphs are exactly the graphs $Q-U$ for which $Q$ is a polarity graph of order $q$ with exactly $q+1$
absolute points, $U$ is a set of $r$ points of $Q$, and the
maximum in \eqref{eq:saving} is attained. Moreover, there is a constant
$K_r$, depending only on $r$, such that for all these $q$ every $C_4$-free graph on $N-r$ vertices with at least
$\ex(N-r,C_4)-q+K_r$ edges is isomorphic to a subgraph of a polarity graph of order $q$. If $r\ge2$, this fails when $K_r$
is replaced by $4$.
\end{theorem}

Theorem~\ref{thm:sharp} gives the best possible constants $K_1=4$
and $K_r=5$ for $2\le r\le6$. This pattern eventually breaks:
$B_9(q)\le q-6$, where $B_r(q)$ is the largest admissible deficit
(see \eqref{eq:nine}).

McCuaig conjectured that extremal graphs are subgraphs of polarity
graphs \cite[Section~3]{fs}. The formulation in \cite[Section~1]{tt}
asks for an induced subgraph of an orthogonal polarity graph,
that is, a polarity graph with $q+1$ absolute points for some order $q$.
Theorem~\ref{thm:fixed} gives this stronger conclusion for every fixed
$r$ and all sufficiently large powers of two $q$ on $N-r$ vertices.
For $r=1$ it was already known by \cite[Theorem~1.4]{sun}.

\paragraph{One edge too many.}
The second question concerns graphs with more edges than the extremal
number. Let $h(n,t)$ be the smallest number of four-cycles in a graph
with $n$ vertices and $\ex(n,C_4)+t$ edges. We count a four-cycle once by
its edge set, and chords are allowed. For sufficiently large powers
of two, He, Ma and Yang proved $h(N,t)=t(q-1)$ for
$1\le t<q^{1/8}/30$ \cite[Theorem~1.9(A)]{hmy4} and asked about the
range up to $q/2$ \cite[Question~10.5]{hmy1}. The full range
$1\le t\le q/2$ is treated in \cite{plane}. On $N-1$ vertices
Sun proved the same formula for $1\le t\le q^{1/4}/1024$
\cite[Theorem~1.1]{sun} and asked how far it extends as $t$ grows with
$q$ \cite[Question~12.2]{sun}. We extend it to a linear range. With one
more vertex deleted the formula changes.

Let $P$ be a graph without a four-cycle. We define the \emph{cost} of a pair of nonadjacent vertices
of $P$ as the number of paths of length three between them in $P$. This is the number of
four-cycles that appear when we join the two vertices. If we add several edges to $P$, their costs are always taken
in $P$, before any edge has been added.

\begin{theorem}[A linear range on $N-1$ and $N-2$ vertices]
\label{thm:super}
There is an absolute constant $c>0$ such that, for every sufficiently
large power of two $q$ and every integer $1\le t\le cq$,
\[
 h(N-1,t)=t(q-1),\qquad h(N-2,t)=t(q-1)-1 .
\]
The graphs that attain these minima are exactly those that arise as follows.
\begin{enumerate}
\item[\textup{(1)}] On $N-1$ vertices, add $t$ edges of cost $q-1$ to an extremal graph in such a way that no four-cycle contains
two or more of the added edges.
\item[\textup{(2)}] On $N-2$ vertices, delete two absolute points from a polarity graph of order $q$ with exactly $q+1$ absolute
points, and add $t$ edges, of which one or two have cost $q-2$ and all others have cost $q-1$. If exactly one of them has cost $q-2$, no four-cycle
contains two or more of the added edges. If two of them have cost $q-2$, there is exactly one four-cycle of this kind.
\end{enumerate}
\end{theorem}

In particular, the first edge above the extremal number forces $q-1$
four-cycles on $N$ and on $N-1$ vertices, but only $q-2$ on $N-2$
vertices. The missing four-cycle can be located. Consider the nucleus $o$ and
an ordinary point $x$. In $Q$ the paths of length three from $o$ to $x$
correspond to the $q$ absolute points other than $a_x$: each of them is
adjacent to $o$ and has exactly one common neighbour with $x$. Deleting
an absolute point $a\ne a_x$ destroys exactly one of these paths. So after
one deletion the cost of the pair $ox$ is $q-1$, as small as the cost of the
cheapest pairs elsewhere. After two such deletions it is only
$q-2$. No other pair costs less than $q-1$, and two edges $ox$ and $oy$
of this kind lie together on a further four-cycle. Hence the total can
drop by one, but not by more. For $3\le r\le6$ every extremal graph has
lost the nucleus, and this edge is no longer available. In these cases we obtain $h(N-r,t)=t(q-1)$ again in a linear range
(Proposition~\ref{prop:more}).

\subsection{From a graph to a matrix, and back to one vertex}
\label{sec:idea}

Let $G$ be a $C_4$-free graph on $N-r$ vertices with few missing edges.
Any two rows of its adjacency matrix have at most one common position.
In the simplest case we can add rows and columns and fill missing
entries, both on and off the diagonal, until every row sum is $k$
while keeping at most one common position per pair of rows. Denote by
$\cM_j(q)$ the set of symmetric zero--one matrices of order $N+j$
with all row sums $k$ in which two different rows have at most one common
position. We index the rows and the columns of such a matrix by the same set of labels. For $C\in\cM_j(q)$ let $C^\circ$ be the graph on the labels that is obtained by clearing the diagonal of $C$. If $G$ is contained in $C^\circ$ and $W$ is the set
of the $r+j$ added labels, then
\begin{equation}\label{eq:level}
 e(G)\le E-rk+\frac{(1-j)k-\tr C}{2}+\sigma_C(W),
\end{equation}
where $\sigma_C(W)$ is the number of ones on the diagonal at $W$ plus the
number of edges of $C^\circ$ inside $W$ (see \eqref{eq:matrixedges}). For $j=0$ the matrix $C$ is an incidence matrix of a plane, and $G$
has a host. We have to exclude $j\ge1$. When $q$ is even and large and $q-1$ is not a square,
$\cM_1(q)$ is empty and every matrix in $\cM_2(q)$ has
trace at least $k$ \cite[Theorem~3.1 and Proposition~4.1]{onevertex}. In $\cM_3(q)$ the trace tends
to infinity with $q$ (Proposition~\ref{prop:trace}). By
\eqref{eq:level} the cases $j=2$ and $j=3$ leave fewer edges than we assume,
and for $j\ge4$ the loss is larger still.

In general not all vertices of $G$ fit into such a matrix. The completion theorem of \cite{onevertex}, which we state as Theorem~\ref{thm:completion}, sets aside a
bounded number of vertices. A count of edges shows that these vertices can be placed in the added
rows, possibly after one vertex $p$ has been removed. It follows that a graph
without a host and with at least $L_r$ edges has the following form. Take
a polarity graph $Q$ with $q+1$ absolute points, delete a set $U$ of
$s=r+1$ points, delete a set $D$ of edges, and join a new vertex $p$ to a
set $T$. The graph has
\[
  E-sk+\sigma_Q(U)+|T|-|D|
\]
edges. The set $T$ is not contained in the neighbourhood of any point of
$U$, since otherwise $p$ could take the place of that point. We also know
that no two points of $T$ have a common neighbour after the deletions.
Section~\ref{sec:local} shows that, under these two conditions,
\[
 \sigma_Q(U)+|T|-|D|\le2s+1\qquad(2\le s\le7).
\]
Equality holds for the triangle in Figure~\ref{fig:triangle}. This proves
\eqref{eq:hostless}.

To prove Theorem~\ref{thm:super} it suffices to rule out a sequence
of counterexamples with $t=o(q)$. Indeed, if no constant worked, we
could take successively $c=1/i$ and $q\ge i$. Such graphs have
$o(q^2)$ four-cycles. Theorem~\ref{thm:removal}
destroys them at a cost of $o(q)$ edges, leaving a graph with a host.
We count paths of length three in that host between the ends of
each edge outside it.

\subsection{Related work}\label{sec:related}

On $N$ vertices, He, Ma and Yang proved that a $C_4$-free graph with at
least $E-\rho q/2$ edges lies in a unique polarity graph, for every fixed
$0<\rho<1$ and sufficiently large even $q$ \cite[Theorem~3.1]{hmy4}.
They proposed the threshold $E-q+3$ and observed the obstruction at
$E-q+2$ \cite[p.~38 and p.~2, footnote~1]{hmy1}. The sharp bound
for large powers of two, the row $r=0$ of Table~\ref{tab:thresholds},
is proved in \cite[Theorem~1.4]{onevertex}. On
$N-1$ vertices the upper bound $E-q$ of Firke, Kosek, Nash and Williford
for even $q$ has been extended to every integer $q\ge2$ by
Russell~\cite{russell}. The notion of a host and the first stability and
supersaturation theorems on $N-1$ vertices are due to
Sun~\cite{sun}. Sun also determines all ways of adding $t$ edges to an
extremal graph on $N-1$ vertices so that exactly $t(q-1)$ four-cycles
appear \cite[Theorem~4.2]{sun}. Together with Theorem~\ref{thm:super} this
list describes all graphs that attain $h(N-1,t)$ for $1\le t\le cq$.

For smaller numbers of vertices, Ma and Yang proved
$\ex(N-r,C_4)\le E-0.92\,rq$ for sufficiently large $r$ with
$r\le0.01q$ \cite[Theorem~1.3]{my}. Theorem~\ref{thm:fixed}
determines the lower order term for fixed $r$ and large powers of
two. Lower bounds have long been
obtained by deleting points from a polarity graph. Abreu, Balbuena and
Labbate \cite{abl} found good sets to delete, and Tait and Timmons
\cite{tt} improved some of their bounds by deleting sets that span many
edges. The saving $s_r(q)$ is the quantity maximized in this method.
Theorem~\ref{thm:fixed} says that, for fixed $r$ and large powers of two, the method gives the
extremal number.

\paragraph{Conventions.}
Throughout the paper $k$, $N$ and $E$ are as in \eqref{eq:notation}. In Theorem~\ref{thm:fixed} the integer $r$ is fixed first, and the
threshold for $q$ depends on $r$. We do not compute the thresholds for $q$ or the
constant $c$. They depend on the completion theorem, on the removal theorem, and on the
proof of Proposition~\ref{prop:trace}, which assumes that there is an infinite sequence of counterexamples and derives a
contradiction. The construction in Figure~\ref{fig:triangle} and
the local bounds in Section~\ref{sec:local} do not depend on such limits. We use that $q$ is a power of two
only to know that there are polarity graphs with exactly $q+1$ absolute points and that $q-1$ is not a square. The upper bounds in
Theorem~\ref{thm:sharp} hold for all large even $q$ for which $q-1$ is not a square, and in particular for all large multiples of four (Remark~\ref{rem:orders}).

\paragraph{Organization.}
Section~\ref{sec:points} collects the facts we need about polarity graphs
with a few points deleted. Section~\ref{sec:reduction} places a graph
with few missing edges in a regular matrix and reduces the problem
to the reattachment of one vertex.
Section~\ref{sec:local} solves this local problem for at most seven deleted points and shows that the
gain is bounded in general. In Section~\ref{sec:sharp} we determine the extremal numbers for every fixed $r$ and prove
Theorem~\ref{thm:sharp}. We complete the proof of
Theorem~\ref{thm:fixed} in Section~\ref{sec:fixed} and prove
Theorem~\ref{thm:super} in Section~\ref{sec:super}.
Section~\ref{sec:questions} contains open questions.

\section{Polarity graphs with points deleted}\label{sec:points}

The extremal graphs in this paper are polarity graphs with a few points
deleted. In this section we count the edges and the paths of length three
that survive such a deletion, and we determine the largest saving of at
most nine points. We state some of the facts for a larger class of
matrices, since the reduction in Section~\ref{sec:reduction} needs them in
this generality.

\subsection{Rows and edges}\label{sec:rows}

For an integer $j$ let $\cM_j(q)$ be the set of symmetric zero--one
matrices of order $N+j$ with all row sums $k$ in which two different rows
have at most one common position. Ones on the diagonal are allowed. Let
$C\in\cM_j(q)$. The rows and the columns of $C$ are indexed by the same
set, and we call its elements \emph{labels}. We write $C(x)$ for the set of
all labels $y$ with $C_{xy}=1$, and we identify it with the row of $x$. So
a common position of two rows is a common element of these sets. A label
$x$ with $C_{xx}=1$ is called a \emph{loop}. Let $C^\circ$ be the graph on
the labels in which two different labels $x$ and $y$ are adjacent when
$C_{xy}=1$. It is obtained by clearing the diagonal of $C$, and it has no
four-cycle.

If $x$ is a loop and $y$ is adjacent to $x$, then $x$ belongs to both rows.
Hence
\begin{equation}\label{eq:loop}
 C(x)\cap C(y)=\{x\}\qquad\text{if $x$ is a loop and $y$ is adjacent to $x$.}
\end{equation}
In particular, two loops are never adjacent, and two neighbours of a loop
are never adjacent. This uses only that two different rows have at most one
common position.

Let $J$ be the all-ones matrix and put
\begin{equation}\label{eq:square}
 H=qI+J-C^2 .
\end{equation}
The entry of $C^2$ at $(x,y)$ is $|C(x)\cap C(y)|$. So the diagonal of $H$
is zero, and for $x\ne y$ the entry $H_{xy}$ is one if the rows of $x$ and
$y$ are disjoint, and zero otherwise. Since $N+q=k^2$, every row sum of $H$
is $q+N+j-k^2=j$. Thus $H$ is the adjacency matrix of a $j$-regular graph,
and in particular $j\ge0$. As $C$ commutes with $J$, it also commutes with
$H$.

For $j=0$ we have $H=0$, and two different rows have exactly one common
position. Then $C$ is the incidence matrix of a projective plane of order
$q$ with a polarity, and $C^\circ$ is a polarity graph. In this case we
write $Q$ for $C^\circ$ and speak of points instead of labels. The loops are
the absolute points. We write $A_Q$ for the set of absolute points and
$N_Q(x)$ for the neighbourhood of a point $x$. If $x\ne y$, the common
position of the two rows is a common neighbour of $x$ and $y$ unless it is
$x$ or $y$. So two different points of a polarity graph have exactly one
common neighbour, with the following exception. By \eqref{eq:loop} they have
none if they are adjacent and one of them is absolute.

Polarity graphs of order $q$ with $q+1$ absolute points exist for every
prime power. We need only powers of two. Take the one-dimensional subspaces
of $\mathbb F_q^3$ as points, and put a one at the position of the points
spanned by $x$ and $y$ when $x_1y_1+x_2y_2+x_3y_3=0$. If $q$ is a power of
two, the absolute points satisfy $x_1^2+x_2^2+x_3^2=(x_1+x_2+x_3)^2=0$. They
are the $q+1$ points of a line.

\paragraph{The number of edges.}
For a set $W$ of labels let $e_C(W)$ be the number of edges of $C^\circ$ with
both ends in $W$, and put
\[
 \sigma_C(W)=\bigl|\{x\in W:C_{xx}=1\}\bigr|+e_C(W).
\]
We call this number the \emph{saving} of $W$. The matrix $C$ has
$(N+j)k=2E+(1+j)k$ ones, and so
$e(C^\circ)=E+\frac12\bigl((1+j)k-\tr C\bigr)$. The degrees of the labels in
$W$ have the sum $k|W|$ minus the number of loops in $W$, and the edges
inside $W$ are counted twice in this sum. So deleting $W$ destroys
$k|W|-\sigma_C(W)$ edges. If $|W|=r+j$, then $C^\circ-W$ has $N-r$ vertices
and
\begin{equation}\label{eq:matrixedges}
 e(C^\circ-W)=E-rk+\frac{(1-j)k-\tr C}2+\sigma_C(W).
\end{equation}
For a polarity graph $Q$ and a set $U$ of points this becomes
\begin{equation}\label{eq:deletion}
 e(Q-U)=E-\frac{|A_Q|-k}2-k|U|+\sigma_Q(U),\qquad
 \sigma_Q(U)=|U\cap A_Q|+e_Q(U).
\end{equation}

\subsection{The nucleus}\label{sec:nucleus}

The following facts are known. The bound for the number of absolute points
is due to Baer \cite{baer}. The structure of a polarity graph of even order
with $q+1$ absolute points is described in
\cite[Lemma~2.7 and Proposition~2.9]{hmy4}, and the parity argument in the
proof also appears in \cite[Lemma~2.6]{sun}.

\begin{lemma}[Absolute points in even order]\label{lem:nucleus}
Let $q$ be even, let $Q$ be a polarity graph of order $q$, and let $A_Q$ be
the set of its absolute points. Then $|A_Q|\ge q+1$. If $|A_Q|>q+1$, then
$|A_Q|\ge q+1+\sqrt q$ and $e(Q)\le E-\frac12\sqrt q$. If $|A_Q|=q+1$, the
following statements hold.
\begin{enumerate}
\item[\textup{(1)}] There is a point $o\notin A_Q$ whose neighbours are
exactly the absolute points.
\item[\textup{(2)}] Every point $x\notin A_Q\cup\{o\}$ has exactly one
absolute neighbour $a_x$ and $q$ other neighbours.
\item[\textup{(3)}] Every edge between two points outside $A_Q\cup\{o\}$
lies in exactly one triangle, and the third vertex of this triangle is also
outside $A_Q\cup\{o\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $C$ be the matrix of $Q$, and let $m_x$ be the number of absolute points
in $C(x)$. By \eqref{eq:square} with $H=0$ we have $C^3=qC+kJ$. The diagonal
entry of $C^3$ at $x$ counts the ordered pairs $(y,z)$ with
$C_{xy}=C_{yz}=C_{zx}=1$. Interchanging $y$ and $z$ fixes precisely the pairs with $y=z$ a loop in $C(x)$. Thus the count has the same
parity as $m_x$. It is equal to $qC_{xx}+k$, which is odd. So $m_x\ge1$ for
every $x$, and $k|A_Q|=\sum_xm_x\ge N>qk$. This proves $|A_Q|\ge k$. On the
vectors orthogonal to the all-ones vector we have $C^2=qI$, and $C$ has
only the eigenvalues $\pm\sqrt q$ there. So $|A_Q|=\tr C$ differs from $k$ by
an integer multiple of $\sqrt q$. Together with \eqref{eq:deletion} for
$U=\varnothing$ this gives the second assertion.

Let $|A_Q|=k$. Then $\sum_x(m_x-1)=k^2-N=q$. Any two different absolute rows
have exactly one common position, and so $\sum_xm_x(m_x-1)=k(k-1)=kq$. Hence
\[
 \sum_x(k-m_x)(m_x-1)=0 .
\]
All terms are nonnegative. So $m_x\in\{1,k\}$ for every $x$, and $m_x=k$ for
exactly one point $o$. The row of $o$ consists of the $k$ absolute points.
Since absolute points are pairwise nonadjacent, $o$ is not absolute. This
proves (1) and (2).

Let $x$ and $y$ be adjacent points outside $A_Q\cup\{o\}$. Neither of them is
absolute, so they have exactly one common neighbour $z$. By \eqref{eq:loop}
two neighbours of an absolute point are not adjacent, and so $z$ is not
absolute. Also $z\ne o$, since the neighbours of $o$ are absolute.
\end{proof}

When $|A_Q|=q+1$ we call $o$ the \emph{nucleus}, as in
\cite[Section~1.2]{sun}, and we call the points outside $A_Q\cup\{o\}$
\emph{ordinary}. We shall use the following consequences without further
mention.
\begin{itemize}
\item There are $N-k-1=q^2-1$ ordinary points. The triangles at an ordinary
point $x$ pair up the $q$ ordinary neighbours of $x$. So $x$ lies in exactly
$q/2$ triangles of ordinary points.
\item Adjacent ordinary points have different absolute neighbours.
\item The pairs of points without a common neighbour are the edges with an
absolute end. These edges form a tree. Indeed, every absolute point is
adjacent to $o$, every ordinary point is adjacent to exactly one absolute
point, and absolute points are pairwise nonadjacent.
\end{itemize}

\subsection{Paths of length three}\label{sec:paths}

A new edge $xy$ in a graph without four-cycles creates one four-cycle for
every path of length three from $x$ to $y$. For polarity graphs the number of
these paths is given in \cite[Lemma~2.8]{hmy4}.

\begin{lemma}[Paths of length three]\label{lem:paths}
Let $C\in\cM_j(q)$, and let $x$ and $y$ be different labels that are not
adjacent in $C^\circ$.
\begin{enumerate}
\item[\textup{(1)}] There are at least $q-1-j$ paths of length three from $x$
to $y$ in $C^\circ$. They are pairwise edge-disjoint, and every label other
than $x$ and $y$ lies on at most two of them.
\item[\textup{(2)}] Let $j=0$, so that $C^\circ$ is a polarity graph $Q$, and
let $z$ be the common neighbour of $x$ and $y$. Then the number of these paths
is exactly
\begin{equation}\label{eq:paths}
 k-\one_{x\in A_Q}-\one_{y\in A_Q}-\one_{z\in A_Q}\ \ge\ q-1 .
\end{equation}
An absolute point other than $x$ and $y$ lies on at most one of them, and on
none of them if it is $z$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $C_{xy}=0$, the entry of $C^3=qC+kJ-CH$ at $(x,y)$ is $k-(CH)_{xy}$, and
$(CH)_{xy}\le j$. So there are at least $k-j$ sequences $x,b,a,y$ in which
consecutive labels have entry one in $C$. Neither $b=y$ nor $a=x$ is possible since $C_{xy}=0$. Such a sequence is a path in
$C^\circ$ unless $b=x$, $a=y$ or $a=b$. In the first case $x$ is a loop and $a$
is the common position $z$ of the rows of $x$ and $y$. In the second case $y$
is a loop and $b=z$. In the third case $a=b=z$, and $z$ is a loop. So there is
at most one exceptional sequence of each kind. If $z$ is a loop, then neither
$x$ nor $y$ is a loop, because they are adjacent to $z$. Hence there are at
most two exceptional sequences, and at least $k-j-2$ paths. For $j=0$ we have
$H=0$, and $z$ always exists. The three exceptional sequences occur exactly
when $x$, $y$ and $z$, respectively, is absolute. This proves
\eqref{eq:paths}.

The label $b$ determines $a$, since $a$ is the common position of the rows of
$b$ and $y$. In the same way $a$ determines $b$. So different paths have
different first edges and different last edges. Their middle edges contain
neither $x$ nor $y$. If two different paths had the same middle edge, they
would use it in opposite directions, and both of its ends would be common
neighbours of $x$ and $y$. So the paths are edge-disjoint. A label $u$ other than $x$ and
$y$ occurs on at most one path in the place of $b$ and on at most one in the
place of $a$. If it occurs in both places, it is a common neighbour of $x$ and
$y$.

Let $j=0$ and let $u\notin\{x,y\}$ be absolute. By the last remark $u$ lies on
at most one path if $u\ne z$. Suppose that $u=z$ lies on a path, and let $v$ be
the other inner vertex. Then $v$ is adjacent to $z$ and to $x$ or $y$. So $z$
has two adjacent neighbours, which contradicts \eqref{eq:loop}.
\end{proof}

\subsection{The largest savings}\label{sec:savings}

We turn to the sets with a large saving. The first lemma holds for all
matrices in $\cM_j(q)$. The second one describes the optimal sets in a polarity
graph.

\begin{lemma}[Savings of at most ten labels]\label{lem:labels}
Let $C$ be a symmetric zero--one matrix in which two different rows have at
most one common position, and let $W$ be a set of $n$ labels.
\begin{enumerate}
\item[\textup{(1)}] If $2\le n\le8$, then $\sigma_C(W)\le2n-2$.
\item[\textup{(2)}] If $n=9$ or $n=10$, then $\sigma_C(W)\le2n-1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $l$ be the number of loops in $W$, let $B$ be the set of the other labels
in $W$, and put $m=|B|=n-l$. For a loop $i\in W$ let $b_i$ be the number of its
neighbours in $B$. By \eqref{eq:loop} the loops are pairwise nonadjacent, and
so are the $b_i$ neighbours of $i$ in $B$. Different loops give different
nonadjacent pairs in $B$, since two labels have at most one common neighbour.
Hence
\begin{equation}\label{eq:setbound}
 \sigma_C(W)\le l+\sum_i\Bigl(b_i-\binom{b_i}2\Bigr)+\binom m2
 \le2l+\binom m2 .
\end{equation}
If $m=0$, the first bound is $n\le2n-2$. If $1\le m\le4$, then
$\binom m2\le2m-2$. So
\begin{equation}\label{eq:few}
 \sigma_C(W)\le2n-2\qquad\text{whenever }m\le4 .
\end{equation}

We need a second estimate for larger $m$. Consider the submatrix of $C$ with
rows and columns in $W$, and let $h$ run over its $n$ row sums. Their sum is
$l+2e_C(W)=2\sigma_C(W)-l$. Two columns of the submatrix have at most one common
one, so $\sum\binom h2\le\binom n2$. Since $(h-3)(h-4)\ge0$, we have
$\binom h2\ge3h-6$. Therefore
\begin{equation}\label{eq:rowcount}
 3\bigl(2\sigma_C(W)-l\bigr)-6n\le\binom n2 .
\end{equation}

Let $2\le n\le8$ and suppose that $\sigma_C(W)\ge2n-1$. Inserting this and
$l=n-m$ in \eqref{eq:rowcount} we obtain $6m\le(n-3)(n-4)\le20$. So $m\le3$,
which contradicts \eqref{eq:few}.

Let $n\in\{9,10\}$ and suppose that $\sigma_C(W)\ge2n$. Now \eqref{eq:rowcount}
gives $6m\le n(n-7)$. For $n=9$ we get $m\le3$, which again contradicts
\eqref{eq:few}. For $n=10$ we get $m\le5$, and then $m=l=5$ by \eqref{eq:few}. The
right side of \eqref{eq:setbound} is $20=2n$. So equality holds in
\eqref{eq:setbound} and in \eqref{eq:rowcount}. The latter shows that every row
sum $h$ is $3$ or $4$. The row of a loop $i$ has the sum $1+b_i$, and equality in
\eqref{eq:setbound} requires $b_i\in\{1,2\}$. So $b_i=2$ for all five loops, and
each nonadjacent pair in $B$ has a common neighbour among the loops. There are
five such pairs, and hence $B$ contains $10-5=5$ edges. Two nonadjacent labels in
$B$ have no common neighbour in $B$. So the edges inside $B$ form a disjoint
union of complete graphs. These have at most three vertices each, because there is
no four-cycle, and five vertices then span at most $3+1$ edges. This is a
contradiction.
\end{proof}

\begin{lemma}[Optimal sets]\label{lem:small}
Let $Q$ be a polarity graph of even order $q$ with exactly $q+1$ absolute
points, and let $o$ be its nucleus, that is, the common neighbour of all
absolute points. Let $U$ be a set of $u$ points, and let
$\sigma_Q(U)$ be the number of absolute points in $U$ plus the number of edges
inside $U$.
\begin{enumerate}
\item[\textup{(1)}] If $u=1$, then $\sigma_Q(U)\le1$, with equality if and only
if the point is absolute.
\item[\textup{(2)}] If $2\le u\le9$, then $\sigma_Q(U)\le2u-2$.
\item[\textup{(3)}] For $u=2$ equality holds in \textup{(2)} if and only if $U$
consists of two absolute points or of an absolute point and a neighbour of it.
For $3\le u\le6$ it holds if and only if $U$ consists of $o$ and $u-1$ absolute
points. For $u=7$ it holds if and only if $U$ consists of $o$ and six absolute
points, or of $o$, the vertices of a triangle of ordinary points and the three
absolute neighbours of these vertices.
\item[\textup{(4)}] If $3\le u\le7$ and equality holds in \textup{(2)}, then no
point outside $U$ has two neighbours in $U$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (1) is clear. We use the notation $l$, $B$, $m$ and $b_i$ of the previous proof
for $W=U$. Thus $l=|U\cap A_Q|$.

(2) For $u\le8$ this is Lemma~\ref{lem:labels}. Let $u=9$ and suppose that
$\sigma_Q(U)\ge17$. Then \eqref{eq:rowcount} gives $6m\le(u-3)(u-4)=30$. By
\eqref{eq:few} we have $m=5$ and $l=4$. A graph without a four-cycle has at most four edges on four
vertices and at most six edges on five vertices. Indeed, with one more edge the degrees would sum to $10$ or
$14$, and the numbers of pairs of neighbours of the single vertices would sum to at least $8$ or $13$. But
there are only $6$ or $10$ pairs of vertices, and no pair can have two common neighbours. If
$o\notin U$, then each of the five points of $B$ has at most one absolute neighbour,
and $\sigma_Q(U)\le4+5+6=15$. If $o\in U$, then $o$ has four neighbours in $U$, and
all of them are absolute. The other four points of $B$ have at most one absolute
neighbour each, and there are at most four edges between them. So
$\sigma_Q(U)\le4+4+4+4=16$. Both cases contradict $\sigma_Q(U)\ge17$.

(3) The case $u=2$ is clear, since two absolute points are not adjacent. Let
$3\le u\le7$ and $\sigma_Q(U)=2u-2$. Inserting this and $l=u-m$ in
\eqref{eq:rowcount} we obtain $6m\le u(u-7)+24\le24$. So $m\le4$. For $m=0$ the
saving is $u<2u-2$. For $m=2$ and $m=3$ the right side of \eqref{eq:setbound} is
smaller than $2u-2$. Hence $m=1$ or $m=4$, and equality holds in
\eqref{eq:setbound}. This means that $b_i\in\{1,2\}$ for every absolute point
$i\in U$, and that every nonadjacent pair in $B$ has a common neighbour in
$U\cap A_Q$.

If $m=1$, the point in $B$ is adjacent to all $u-1\ge2$ absolute points of $U$, and so
it is $o$.

Let $m=4$. Then $l=u-4\le3$. Suppose that the four points of $B$ are ordinary.
They do not form a complete graph, since $Q$ has no four-cycle. So $B$ contains two
nonadjacent points $y,y'$. They have a common absolute neighbour $i\in U$, and $b_i=2$.
Let $w$ be one of the other two points of $B$. If $w$ were not adjacent to $y$, these
two points would have a common absolute neighbour. This can only be $i$, which has
no further neighbour in $B$. So $w$ is adjacent to $y$, and likewise to $y'$. Both
other points of $B$ are thus common neighbours of $y$ and $y'$, a contradiction. Therefore
$o\in B$. Let $x$ be one of the three ordinary points in $B$. It is not adjacent to
$o$, so $a_x\in U$. Since $a_x$ is also adjacent to $o$ and $b_{a_x}\le2$, the three
ordinary points have different absolute neighbours. Hence $l=3$ and $u=7$. No two of the
ordinary points have a common absolute neighbour, and so they are pairwise adjacent.

Conversely, $o$ and $u-1$ absolute points have the saving $2(u-1)$. The second set for
$u=7$ has three absolute points, three edges at $o$, three edges between the vertices of the triangle and
their absolute neighbours, and three edges of the triangle. Its saving is $12$.

(4) We show that the rows of any two points in $U$ have their common position in $U$.
Since this position is unique, no point outside $U$ is then adjacent to two points in $U$. For two absolute points the common
position is $o$, and for $o$ and an absolute point $a$ it is $a$. This settles the
first kind of set. Let $U$ consist of $o$, a triangle $x_1x_2x_3$ and the points
$a_i=a_{x_i}$. The common position is $a_i$ for $o$ and $x_i$ and also for $x_i$ and
$a_i$. It is the third vertex of the triangle for $x_i$ and $x_j$, and it is $x_j$ for $x_i$ and $a_j$ with
$i\ne j$.
\end{proof}

Recall that $s_r(q)$ is the largest saving of $r$ points in a polarity graph of order
$q$ with $q+1$ absolute points. The nucleus and $r-1$ absolute points save $2r-2$. So
for every even $q\ge8$ for which such a graph exists,
\begin{equation}\label{eq:smallsavings}
 s_1(q)=1,\qquad s_r(q)=2r-2\quad(2\le r\le9).
\end{equation}

\begin{lemma}[One more point]\label{lem:increment}
Suppose that there is a polarity graph of even order $q$ with exactly $q+1$
absolute points, and let $2\le r\le q$. Then $s_{r+1}(q)\ge s_r(q)+2$.
\end{lemma}
\begin{proof}
Adding a point $x$ to a set $U$ increases the saving by
$\one_{x\in A_Q}+|N_Q(x)\cap U|$. Let $U$ be a set of $r$ points with the largest
saving. If $o\in U$, we add an absolute point outside $U$. If $o\notin U$ and $U$
contains at least two absolute points, we add $o$. If some ordinary point of $U$ has
its absolute neighbour outside $U$, we add this neighbour. In each case the saving
grows by at least two.

In the remaining case $U$ contains neither $o$ nor two absolute points, and the absolute
neighbour of every ordinary point of $U$ is in $U$. So $U$ consists of one absolute point
and $r-1$ ordinary neighbours of it, which are pairwise nonadjacent. Its saving is $r$.
For $r\ge3$ this is smaller than $2r-2$, a contradiction. For $r=2$ two absolute points
have the same saving, and we add $o$ to them.
\end{proof}

These lemmas describe the extremal graphs and give the numbers $s_r$ in
Table~\ref{tab:thresholds}. We next show that a graph without a host and with sufficiently many
edges arises from a polarity graph by deleting points and edges and adding one vertex.

\section{Reduction to regular matrices}\label{sec:reduction}

Recall that a graph has a host if it is isomorphic to a subgraph of a polarity
graph of order $q$. In this section we consider graphs without a host that have
almost $E-(r+1)k$ edges or more. We show that such a graph arises from a polarity
graph when we delete $r+1$ points, delete some edges, and add one new vertex. The
only other possibility is that it lies in a matrix with two extra rows, and then
we can bound the number of its edges directly.

\subsection{Completion and traces}\label{sec:completion}

A graph without a four-cycle and with few missing edges can be completed to a
matrix in some $\cM_j(q)$, apart from a bounded number of vertices. The general
theorem is proved in \cite{onevertex}. We state it in the form that we need.

\begin{theorem}[Completion {\cite[Lemma~5.1]{onevertex}}]\label{thm:completion}
Let $r\ge0$ be an integer and let $K\ge0$ be a real number. There are constants
$\kappa$ and $q_0$, depending only on $r$ and $K$, such that the following holds
for every integer $q\ge q_0$. Let $G$ be a $C_4$-free graph on $N-r$ vertices with
at least $E-(r+1)k-K$ edges. Then there are a set $S$ of vertices of $G$, a set $R$
of new labels and a matrix $C\in\cM_j(q)$ with
\[
 |S|\le\kappa,\qquad |R|\le\kappa,\qquad j=|R|-|S|-r\ge0 ,
\]
whose rows and columns are indexed by $V\cup R$, where $V=V(G)\setminus S$, such that
the following statements hold.
\begin{enumerate}
\item[\textup{(1)}] If $xy$ is an edge of $G$ with $x,y\in V$, then $C_{xy}=1$.
\item[\textup{(2)}] For $a\in S$ let $T_a$ be the set of neighbours of $a$ in $V$, and
put $t_a=|T_a|$. Then $t_a\le k+\kappa$. If $t_a\ge q/100$, there is a label $u\in R$
whose row contains all but at most $\kappa$ elements of $T_a$.
\item[\textup{(3)}] For every set $I\subseteq S$,
\[
 \tr C+2\sum_{a\in I}(k-t_a)\le(3-j)k+\kappa .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Apply \cite[Lemma~5.1]{onevertex} with $c_0=-r$, $L=r+2$
and $\tau=1/100$. For $q\ge r+1+K$ our edge bound implies
$e(G)\ge E-Lq$. Statements (1) and (2) follow directly.
In inequality (14) there, the nonnegative count of missing ordered
pairs may be dropped. Substituting $E-e(G)\le(r+1)k+K$ gives
\[
 \tr C+2\sum_{a\in I}(k-t_a)
 \le (1-2r-j)k+2(r+1)k+2K+C_0
 = (3-j)k+2K+C_0 ,
\]
where $C_0$ is the constant of that lemma. Take $\kappa=C_0+2K$.
\end{proof}
The set $S$ contains every vertex of degree less than $99q/100$.
The construction of the matrix assumes no projective plane.

Traces enter when we ask which values of $j$ can occur. For $j\in\{1,2\}$ we quote the
following result.

\begin{theorem}[One and two extra rows {\cite[Theorem~3.1 and Proposition~4.1]{onevertex}}]\label{thm:onetwo}
Let $q\ge100$ be an even integer for which $q-1$ is not a square. Then $\cM_1(q)$ is empty, and
$\tr C\ge q+1$ for every $C\in\cM_2(q)$.
\end{theorem}

These are Theorem~3.1 and Proposition~4.1 of \cite{onevertex}.
For $4\mid q$, the design conditions of Bose and Connor
\cite[Theorem~9]{boseconnor} require $q+1$ to be a square if a
matrix in $\cM_1(q)$ exists. For a power of two $q>8$ this is
impossible: if $q+1=u^2$, the powers of two $u-1$ and $u+1$
differ by two and hence are $2$ and $4$. The symmetric trace
theorem covers every multiple of four $q\ge100$, since
$q-1\equiv3\pmod4$. When $q$ is even and $q-2$ is not a square,
Howe, Huffman, Kohlmeyer and Kruer \cite[Proposition~9.3]{hhkk}
proved the bound $q-3$ for two extra rows. We need $q+1$.

\subsection{Three extra rows}\label{sec:three}

For $j=3$ we need only that the trace is unbounded.

\begin{proposition}[Three extra rows]\label{prop:trace}
For every number $\kappa$ there is an integer $q_1$ such that the following holds for every even
$q\ge q_1$. Let $C\in\cM_3(q)$. So $C$ is a symmetric zero--one matrix of order $q^2+q+4$ with all row
sums $q+1$ in which two different rows have at most one common position. Then $\tr C>\kappa$.
\end{proposition}
\begin{proof}
Suppose that the assertion is false for some $\kappa$. Then there are infinitely many even $q$ with a
matrix $C\in\cM_3(q)$ whose trace $b$ is at most $\kappa$. All estimates below are for these matrices and $q\to\infty$, and
the constants in them depend only on $\kappa$. Let $H$ be the matrix in \eqref{eq:square}. It is the adjacency
matrix of a $3$-regular graph on the labels, and it commutes with $C$. Two labels are
joined in $H$ if their rows in $C$ are disjoint. Let $F$ be the entrywise product of $C$ and
$H$, and put $D=C-F$ and $M=H-F$. Thus $F$ describes the pairs of labels at which both $C$ and $H$
have a one. We write $F(x)$, $D(x)$, $M(x)$ and $H(x)$ for the sets of positions of the ones in the
rows of $x$, and put $t_x=|F(x)|$. A loop $x$ has $t_x=0$, since for $y\in F(x)$ the label $x$
would be a common position of the disjoint rows of $x$ and $y$.

In the loopless case the local inequality \eqref{eq:collision}
is Alc\'antara's triangle-edge inequality \cite{alcantara}.
Compare the triangle count of Boza \cite[Theorem~4]{boza} and
the pair-counting argument of Kawane \cite{kawane} for the
related cycle--star Ramsey problem. Here we must also handle
a bounded, possibly positive, number of loops.

\paragraph{Most labels have $t_x=1$.}
As in the proof of Lemma~\ref{lem:nucleus}, the diagonal entry of $C^3$ at $x$ has the same parity as
the number of loops in $C(x)$. By \eqref{eq:square} it is the diagonal entry of $qC+kJ-CH$, which is
$qC_{xx}+k-t_x$. Since $q$ is even, the number of loops in $C(x)$ and the number $t_x$ have different
parity. So if $t_x$ is even, then $x$ lies in the row of a loop.

Expanding $CH=HC$ gives $DF+CM=FD+MC$. At no position are both $DF$ and $FD$ positive. Indeed, if
$(DF)_{xz}>0$, there is a label $y$ with $D_{xy}=F_{yz}=1$, and if $(FD)_{xz}>0$, there is a label $y'$
with $F_{xy'}=D_{y'z}=1$. Here $y\ne y'$, because $D$ and $F$ have no common one, and $x\ne z$ for the
same reason. So the rows of $x$ and $z$ would have the two common positions $y$ and $y'$. Hence $DF\le MC$
entrywise. Let $D_{xy}=1$. For each $z\in F(y)$ there is then a label $u\in M(x)$ with $C_{uz}=1$.
We have $u\ne y$, because $M_{xy}=0$. The same $u$ cannot serve two labels $z$, since these
would be common positions of the rows of $u$ and $y$. Therefore
\begin{equation}\label{eq:collision}
 t_y\le|M(x)|=3-t_x\qquad\text{whenever }D_{xy}=1 .
\end{equation}
If $t_x=3$, then $x$ is not a loop, and all $k-3$ labels $y\in D(x)$ have $t_y=0$. They lie in the rows
of the $b$ loops, and $C(x)$ has at most one common position with each of these rows. So $k-3\le b$, which
is false for large $q$. Hence $t_x\le2$ for all $x$. We call $x$ \emph{good} if $t_x=1$, and then we write
$F(x)=\{f(x)\}$. All other labels lie in the rows of the loops, and so there are only $O(q)$ of them.
If $x$ and $f(x)$ are good, then $f(f(x))=x$.

\paragraph{Most labels lie in complete components of $H$.}
For a good label $y$ the set $M(y)$ has two elements. Let $Y$ be the set of good labels $y$ for which
these two are not joined in $H$. Let $P$ be the set of pairs $(x,u)$ such that $x$ and $f(x)$ are good,
$u\in M(x)$, and $f(x)$ and $u$ are not joined in $H$.

Let $(x,u)\in P$, and let $y$ be the common position of the rows of $f(x)$ and $u$ in $C$. Then
$y\ne x$, because $C_{ux}=0$. Comparing the entries of $CH=HC$ at $(x,y)$ we get
\[
 |C(x)\cap H(y)|=|H(x)\cap C(y)|\ge2 ,
\]
since $f(x)$ and $u$ lie in the second set. Two labels in $C(x)\cap H(y)$ determine $x$, as their rows
have only one common position. Suppose first that $y$ is not good. There are $O(q)$ such labels $y$, at most three choices
for two labels in $H(y)$, and at most two choices for $u$ when $x$ is given. So only $O(q)$ pairs $(x,u)$
arise in this way. Now let $y$ be good. If $f(y)$ were in $C(x)$, then the rows of $x$ and $y$ would share
$f(x)$ and $f(y)$. So these would be equal, and $y\in F(f(x))=\{x\}$ would follow, which is false. Hence $C(x)\cap H(y)=M(y)$.
The two labels in $M(y)$ have the common position $x$ and are not joined in $H$, and so $y\in Y$. Now $y$
determines $x$. It also determines $u$, because $H(x)\cap C(y)=\{f(x),u\}$. Therefore
$|P|\le|Y|+O(q)$.

Conversely, let $y\in Y$ and $u\in M(y)$, and suppose that $u$ and $f(u)$ are good. We claim that
$(u,y)\in P$. Otherwise $f(u)$ and $y$ are joined in $H$. If $f(u)=f(y)$, then $y\in F(f(u))=\{u\}$, which is
false. So $f(u)$ is the other element of $M(y)$. But it is joined to $u$ in $H$, contrary to $y\in Y$. This
proves the claim. Only $O(q)$ labels have a label that is not good at distance at most two in $H$. Hence
$2|Y|\le|P|+O(q)$, and both $|Y|$ and $|P|$ are $O(q)$.

Consider a label $x$ such that $x$ and $f(x)$ are good, $x\notin Y$, and no pair $(x,u)$ belongs to $P$.
Its three neighbours in $H$ are pairwise joined. So $x$ lies in a component of $H$ that is a
complete graph on four labels. All but $O(q)$ labels have this property.

\paragraph{The trace.}
The diagonal entry of $CH$ at $x$ is $t_x$, and so
\begin{equation}\label{eq:traceone}
 \tr\bigl(C(H-3I)\bigr)=\sum_xt_x-3b=N+O(q).
\end{equation}
We compute the same trace on the eigenspaces of $H$, which are preserved by $C$. The eigenvalue $3$
contributes nothing. Let $\tau$ be the trace of $C$ on the eigenspace of the eigenvalue $-1$, which contributes $-4\tau$.
The complete components of $H$ give only the eigenvalues $3$ and $-1$, and so the remaining eigenspaces
have total dimension $O(q)$. They are orthogonal to the all-ones vector. So $C^2=qI-H$ there,
the norm of $C$ is at most $\sqrt{q+3}$, and the norm of $H-3I$ is at most $6$. Hence
\begin{equation}\label{eq:tracetwo}
 \tr\bigl(C(H-3I)\bigr)=-4\tau+O(q^{3/2}).
\end{equation}

We show that $\tau=O(q^{3/2})$. Let $\mathcal V$ be a space with a rational basis that is preserved by
$C$ and on which $C^2=mI$, where $m$ is a positive integer but not a square. Then the trace of $C$ on
$\mathcal V$ is rational and an integer multiple of $\sqrt m$, and so it is zero. On the eigenspace of $-1$
we have $C^2=(q+1)I$. On the eigenspace of $3$, the all-ones vector is an eigenvector of $C$ for the eigenvalue $k$, and $C^2=(q-3)I$
on the vectors orthogonal to it. The numbers $q+1$ and $q-3$ differ by four, and for $q>3$ they are not
both squares. If $q+1$ is not a square, then $\tau=0$. If $q-3$ is not a square, then the
eigenspace of $3$ contributes exactly $k$ to $\tr C$. So $b=k+\tau+O(q^{3/2})$, and $\tau=O(q^{3/2})$ because $b$
is bounded. In both cases \eqref{eq:traceone} and \eqref{eq:tracetwo} contradict each other for
large $q$.
\end{proof}

We have assumed that there are infinitely many counterexamples, and we do not compute $q_1$.

\subsection{All but one vertex}\label{sec:onevertex}

Let $G$ be a graph without a four-cycle, and suppose that a part of $G$ lies in a graph $P$ of the form
$C^\circ-W$. If $G$ has an edge $xy$ outside $P$, then every path of length three from $x$ to $y$ in $P$ has an
edge that is missing in $G$. We need to know how many missing edges are forced by several edges $xy$.

\begin{lemma}[Edges on several families of paths]\label{lem:families}
Let $P$ be a $C_4$-free graph. For nonadjacent vertices $x$ and $y$ let $\mathcal P(xy)$ be the set of all
paths of length three from $x$ to $y$ in $P$.
\begin{enumerate}
\item[\textup{(1)}] Let $x,y,x',y'$ be four different vertices such that $xy$ and $x'y'$ are nonadjacent
pairs. Then at most $14$ edges lie both on a path in $\mathcal P(xy)$ and on a path in
$\mathcal P(x'y')$.
\item[\textup{(2)}] Let $x,y,z$ be pairwise nonadjacent. Then at most three edges lie on paths of all
three families $\mathcal P(xy)$, $\mathcal P(yz)$ and $\mathcal P(xz)$.
\end{enumerate}
\end{lemma}
\begin{proof}
An edge on a path in $\mathcal P(xy)$ either contains $x$ or $y$, or it is the middle edge of the path and
joins a neighbour of $x$ to a neighbour of $y$. Two different vertices have at most one common neighbour.

(1) At most four edges join $\{x,y\}$ to $\{x',y'\}$. Let $xb$ be an edge with $b\notin\{x',y'\}$ that lies on a path in
$\mathcal P(x'y')$. It is the middle edge of this path. So $b$ is a neighbour of $x'$ or of $y'$, and hence the common neighbour of $x$
and one of these two vertices. This gives at most two edges at $x$. In the same way we obtain at most eight edges
for the four vertices $x,y,x',y'$. Finally, let $ba$ be a middle edge in both families, where $b$ is adjacent
to $x$ and $a$ is adjacent to $y$. Then $b$ is adjacent to $x'$ and $a$ to $y'$, or conversely. In each case
$b$ and $a$ are determined as common neighbours. This gives at most two further edges.

(2) An edge $xb$ does not lie on a path in $\mathcal P(yz)$. It is not an end edge of such a path, because $x$ is not adjacent
to $y$ or $z$. For the same reason it is not a middle edge. So an edge $uv$ that lies on paths of all three
families contains none of $x,y,z$ and is a middle edge each time. For any two of the vertices $x,y,z$ one is
adjacent to one end of $uv$ and the other one is adjacent to the other end. So each of the three is adjacent to an end, at most one
is adjacent only to $u$, and at most one only to $v$. At most one of them is adjacent to both ends, since there is no
four-cycle. So all three cases occur. If $z$ is adjacent to both ends, then one end is the common neighbour of $z$ and $x$ and
the other end is the common neighbour of $z$ and $y$. Therefore the edge is determined by the choice of $z$.
\end{proof}

\begin{proposition}[All but one vertex]\label{prop:onevertex}
Let $r\ge0$ be an integer and let $K\ge0$ be a real number. Let $q$ be an even integer that is sufficiently
large in terms of $r$ and $K$, and suppose that $q-1$ is not a square. Let $G$ be a $C_4$-free graph on $N-r$ vertices without a host and with at
least $E-(r+1)k-K$ edges. Then at least one of the following statements holds.
\begin{enumerate}
\item[\textup{(1)}] There is a vertex $p$ of $G$ such that $G-p$ is isomorphic to a subgraph of $Q-U$, where
$Q$ is a polarity graph of order $q$ and $U$ is a set of $r+1$ points of $Q$.
\item[\textup{(2)}] There are a matrix $C\in\cM_2(q)$ and a set $W$ of $r+2$ labels such that $G$ is
isomorphic to a subgraph of $C^\circ-W$. In this case
\begin{equation}\label{eq:twobound}
 e(G)\le E-(r+1)k+\sigma_C(W),
\end{equation}
where $\sigma_C(W)$ is the number of loops in $W$ plus the number of edges of $C^\circ$ inside $W$.
\end{enumerate}
\end{proposition}
\begin{proof}
In this proof $O(1)$ stands for a quantity that is bounded in terms of $r$ and $K$. We apply
Theorem~\ref{thm:completion} and use its notation. Statement (3) with $I=\varnothing$ gives $j\le3$ for large $q$,
because $\tr C\ge0$. By Theorem~\ref{thm:onetwo} we have $j\ne1$. If $j=3$, then $\tr C\le\kappa$,
which contradicts Proposition~\ref{prop:trace} for large $q$. So $j=0$ or $j=2$. In both cases
$\tr C\ge k$, by Lemma~\ref{lem:nucleus} for $j=0$ and by Theorem~\ref{thm:onetwo} for $j=2$. Now (3) becomes
\begin{equation}\label{eq:ledger}
 2\sum_{a\in I}(k-t_a)\le(2-j)k+O(1)\qquad\text{for every }I\subseteq S .
\end{equation}

\paragraph{Labels for the vertices in $S$.}
For every $a\in S$ with $t_a\ge q/100$ we choose a label $\varphi(a)\in R$ as in (2). Two of the sets $T_a$ have at most one
common element, because $G$ has no four-cycle. So if several elements of $S$ have the same label $u$, then the sum of
their numbers $t_a$ is at most $|C(u)|+O(1)=k+O(1)$.

Let $S'\subseteq S$ be a set on which $\varphi$ is defined and injective. Let $P$ be the subgraph of $C^\circ$ induced on
$V\cup\varphi(S')$. We identify $a\in S'$ with $\varphi(a)$ and regard $G[V\cup S']$ as a graph on the vertex set of $P$.
By (1) and (2) all but $O(1)$ of its edges belong to $P$. Only $O(1)$ labels of $C$ are not vertices of $P$.
So by Lemma~\ref{lem:paths} two nonadjacent vertices of $P$ are joined by at least $q-O(1)$ pairwise edge-disjoint paths of length
three in $P$. If $G[V\cup S']$ has an edge outside $P$, then each of the paths between its ends contains an edge of $P$ that
is missing in $G$. Therefore
\begin{equation}\label{eq:missing}
 G[V\cup S']\subseteq P\qquad\text{if fewer than $q-O(1)$ edges of $P$ are missing in $G$.}
\end{equation}

\paragraph{The case $j=2$.}
Now \eqref{eq:ledger} gives $t_a\ge k-O(1)$ for every $a\in S$. So $\varphi$ is defined on $S$, and it is injective,
since two elements with the same label would have $t_a$ with sum at most $k+O(1)$. Take $S'=S$, and let
$W=R\setminus\varphi(S)$. Then $|W|=|R|-|S|=r+2$ and $P=C^\circ-W$. By \eqref{eq:matrixedges} and $\tr C\ge k$,
\[
 e(P)=E-rk-\frac{k+\tr C}2+\sigma_C(W)\le E-(r+1)k+\sigma_C(W)=E-(r+1)k+O(1).
\]
Since $e(G)\ge E-(r+1)k-K$ and all but $O(1)$ edges of $G$ belong to $P$, only $O(1)$ edges of $P$ are missing in $G$. So
$G\subseteq P$ by \eqref{eq:missing}, and (2) holds.

\paragraph{The case $j=0$.}
Now $C$ is the matrix of a polarity graph $Q$, and \eqref{eq:ledger} says that
\[
 \sum_{a\in I}(k-t_a)\le k+O(1)\qquad\text{for every }I\subseteq S .
\]
So the numbers $t_a$ of any two, three or four elements of $S$ have a sum of at least $k-O(1)$,
$2k-O(1)$ or $3k-O(1)$, respectively. We draw four conclusions. At most one element has $t_a<q/100$. No
three elements have the same label. There is at most one pair of elements with the same label. If there is such a pair, then no
element has $t_a<q/100$. In each case the sum would otherwise be too small, since elements with the same label
contribute at most $k+O(1)$ together.

Suppose first that there is an element $p$ with $t_p<q/100$ or a pair with the same label. In the second case let $p$
be an element of the pair for which $t_p$ is smallest. Then $t_p\le\frac12k+O(1)$, and $\varphi$ is defined and injective on
$S'=S\setminus\{p\}$. Here $P=Q-U$ with $|U|=|R|-|S|+1=r+1$. By \eqref{eq:deletion} and $|A_Q|\ge k$ the
graph $P$ has at most $E-(r+1)k+O(1)$ edges, while $G-p$ has at least $E-(r+1)k-\frac12k-O(1)$ edges. So at most
$\frac12k+O(1)$ edges of $P$ are missing in $G$, and \eqref{eq:missing} gives $G-p\subseteq P$. Thus (1) holds.

Suppose now that $\varphi$ is defined and injective on $S$. Then $P=Q-U$ with $|U|=r$. Let $F$ be the set of edges
of $G$ outside $P$, and let $L$ be the set of edges of $P$ that are missing in $G$. We have $|F|=O(1)$, and $F$ is not empty,
because $G$ has no host. By \eqref{eq:deletion},
\[
 |L|=e(P)-e(G)+|F|\le k+O(1).
\]
For every $xy\in F$ the set $L$ contains an edge of each path of length three from $x$ to $y$ in $P$. So it contains at
least $q-O(1)$ edges on paths in $\mathcal P(xy)$. If $F$ contained two disjoint edges, then
$|L|\ge2(q-O(1))-14$ by Lemma~\ref{lem:families}(1). If $F$ contained a triangle, then
$2|L|+3\ge3(q-O(1))$ by Lemma~\ref{lem:families}(2). Both are impossible for large $q$. So any two edges in $F$ have a common vertex,
and $F$ contains no triangle. Hence all edges in $F$ have a common vertex $p$, and
$G-p\subseteq P-p=Q-(U\cup\{p\})$. Again (1) holds.
\end{proof}

It remains to attach the vertex $p$ again. From now on the order $q$ plays almost no role. For
Theorem~\ref{thm:sharp} we are left with a problem about at most seven deleted points.

\section{Reattaching one vertex}\label{sec:local}

\subsection{Two conditions}\label{sec:conditions}

Let $Q$ be a polarity graph of order $q$, and let $U$ be a set of $s\ge1$ points of $Q$. Let
$D$ be a set of edges of $Q-U$, and let $T$ be a set of points of $Q-U$. We delete $U$ and $D$, and we join a
new vertex $p$ to all points in $T$. The new graph has $N-s+1$ vertices. We impose two
conditions.
\begin{gather}
 T\not\subseteq N_Q(i)\qquad\text{for every }i\in U.\label{eq:notrow}\\
 \text{No two points in $T$ have a common neighbour in }Q-U-D.\label{eq:free}
\end{gather}
The second condition says that the new graph has no four-cycle. If the first one fails for a point
$i$, then $p$ can take the place of $i$, and the new graph is contained in $Q$. So both conditions hold
whenever the new graph has neither a four-cycle nor a host. Put
\[
 t=|T|,\qquad d=|D|,\qquad g=t-d .
\]
We call $g$ the \emph{gain}. By \eqref{eq:deletion} the new graph has
\begin{equation}\label{eq:attached}
 E-\frac{|A_Q|-k}2-sk+\sigma_Q(U)+g
\end{equation}
edges. With no points deleted, Howe, Huffman, Kohlmeyer and Kruer
\cite[(2.4)]{hhkk} proved that the gain is at most two. With points
deleted we must bound the sum of the saving and the gain.

\begin{theorem}[The local bound]\label{thm:local}
Let $Q$ be a polarity graph of even order $q$ with exactly $q+1$ absolute points, and let $2\le s\le7$. Let
$U$ be a set of $s$ points of $Q$, let $D$ be a set of edges of $Q-U$, and let $T$ be a set of points of $Q-U$.
Suppose that $T$ is not contained in the neighbourhood in $Q$ of any point in $U$, and that no two points in $T$ have
a common neighbour in $Q-U-D$. Then
\[
 \sigma_Q(U)+|T|-|D|\le2s+1,
\]
where $\sigma_Q(U)$ is the number of absolute points in $U$ plus the number of edges of $Q$ inside $U$.
If $q\ge s+1$, equality holds for suitable sets $U$, $D$ and $T$.
\end{theorem}

The saving alone is at most $2s-2$ by Lemma~\ref{lem:small}. The theorem says that a gain can raise the sum
by only three above this number. For some sets $U$ the gain itself is larger than three, but then
the saving is smaller.

\subsection{The triangle construction}\label{sec:triangle}

We begin with the example from the introduction. The next lemma shows that it has no host.

\begin{lemma}[No host]\label{lem:nohost}
Let $Q$ be a polarity graph of order $q$, let $U$ be a set of $s$ points of $Q$, and let $G$ be obtained from $Q-U$
by deleting a set $D$ of $d$ edges and adding a vertex $p$ with neighbourhood $T$. Suppose that two points
in $T$ have a common neighbour in $Q-U$ and that $2s+d<q-1$. Then $G$ is not isomorphic to a subgraph of a polarity
graph of order $q$.
\end{lemma}
\begin{proof}
Put $P=Q-U$. Suppose that $G$ is a subgraph of a polarity graph $Q'$ of order $q$, and let
$R$ be the subgraph of $Q'$ induced on the vertex set of $P$. Then $P-D\subseteq R$.

Let $x$ and $y$ be nonadjacent in $P$. By Lemma~\ref{lem:paths} there are at least $q-1$ pairwise edge-disjoint paths
of length three between them in $Q$. At most $2s$ of them meet $U$, and at most $d$ contain an edge in $D$. So at
least one of them is contained in $P-D$, and hence in $R$. Since $Q'$ has no four-cycle, $x$ and $y$ are not adjacent in $R$.
This proves $R\subseteq P$.

Now suppose that $P$ has an edge $xy$ that is not in $R$. The graph $R$ arises from $Q'$ by deleting $s$ points. So by
Lemma~\ref{lem:paths}, applied to $Q'$, it contains at least $q-1-2s>0$ paths of length three between $x$ and $y$. Together
with the edge $xy$ they form four-cycles in $P$, which is impossible. Hence $R=P$.

By assumption two points in $T$ have a common neighbour in $P=R$. In $Q'$ they are also adjacent to $p$. So
$Q'$ has a four-cycle, a contradiction.
\end{proof}

\begin{lemma}[The triangle construction]\label{lem:triangle}
Let $r\ge1$, and let $Q$ be a polarity graph of even order $q\ge r+2$ with exactly $q+1$ absolute points and with nucleus $o$.
Let $x_1x_2x_3$ be a triangle of ordinary points, and let $a_i$ be the absolute neighbour of $x_i$. Delete $o$ and $r$ absolute points other than
$a_1,a_2,a_3$, delete the three edges of the triangle, and join a new vertex to $x_1,x_2,x_3,a_1,a_2,a_3$.
The new graph is $C_4$-free and has $N-r$ vertices and
\[
 E-(r+1)k+2r+3=E-(r+1)q+r+2
\]
edges, and \eqref{eq:notrow} holds. If $q>2r+6$, the graph has no host.
\end{lemma}
\begin{proof}
The points $a_1,a_2,a_3$ are distinct, because two vertices of the triangle have only the third one as a common neighbour.
We list the common neighbours in $Q$ of the pairs of neighbours of the new vertex. For $a_i$ and $a_j$ it is $o$, which has been deleted.
For $x_i$ and $x_j$ it is the third vertex of the triangle, and for $x_i$ and $a_j$ with $i\ne j$ it is $x_j$. Both paths use an edge of the triangle,
and these edges have been deleted. The adjacent points $x_i$ and $a_i$ have no common neighbour, because $a_i$ is absolute.
So \eqref{eq:free} holds, and the graph has no four-cycle. The last pair also shows that no point is adjacent to all six points, and this is stronger than
\eqref{eq:notrow}. The deleted points save $2r$, and the gain is $6-3=3$. Now \eqref{eq:attached} with $|A_Q|=k$ gives the number of edges. In $Q$ without the deleted points, $x_1$ and $x_2$ have the common neighbour $x_3$. So
Lemma~\ref{lem:nohost} applies with $s=r+1$ and $d=3$ if $2r+5<q-1$.
\end{proof}

With $r=s-1$ we obtain the last assertion of Theorem~\ref{thm:local}. The rest of this section contains the proof of the upper bound.

\subsection{Pairs of points in \texorpdfstring{$T$}{T}}\label{sec:pairs}

In this subsection $Q$ may have any order and any number of absolute points, unless we say otherwise. We use the
notation of Section~\ref{sec:conditions}. For $i\in U$ put
\[
 M_i=T\cap N_Q(i),\qquad m_i=|M_i| .
\]
Two of these sets have at most one common point. Let $x\in T\setminus M_i$ and $y\in M_i$, and suppose that $x$ and $y$ have no
common neighbour in $Q$. Then $x$ and $y$ are adjacent, and so $y$ is the common neighbour of $x$ and $i$.
We note the consequence that
\begin{equation}\label{eq:oneexception}
 \text{for each $x\in T\setminus M_i$ at most one $y\in M_i$ has no common neighbour with $x$.}
\end{equation}

The first lemma treats the case in which $T$ is almost contained in a neighbourhood.

\begin{lemma}[One point outside a row]\label{lem:single}
Suppose that \eqref{eq:free} holds and that $T\setminus N_Q(i)=\{x\}$ for a point $i\in U$. Then at least
$g-2$ points in $U\setminus\{i\}$ are adjacent to $x$ and to a point in $M_i$. In particular, $g\le s+1$.
\end{lemma}
\begin{proof}
The set $M_i$ has $t-1$ points. By \eqref{eq:oneexception} at least $t-2$ of them have a common neighbour with $x$. For such a
point $y$ let $w_y$ be this common neighbour. We have $w_y\ne i$, since $x\notin N_Q(i)$. Different points $y$ and $y'$ in $M_i$ have
only $i$ as a common neighbour, and so $w_y\ne w_{y'}$. If $w_y\notin U$, then by \eqref{eq:free} one of the edges $xw_y$ and $yw_y$
belongs to $D$. We claim that an edge in $D$ occurs for only one $y$ in this way. An edge at $x$ determines $w_y$ and hence $y$. An
edge that does not contain $x$ could occur for two points only if $yw_y=y'w_{y'}$ with $y=w_{y'}$ and $y'=w_y$. Then $y$ and $y'$ would
both be adjacent to $x$ and to $i$, which is impossible. So at most $d$ of the points $w_y$ lie outside $U$, and at least $t-2-d=g-2$ of
them lie in $U\setminus\{i\}$.
\end{proof}

We now bring $D$ into the set $T$.

\begin{lemma}[Normal form]\label{lem:normal}
Suppose that \eqref{eq:notrow} and \eqref{eq:free} hold. Then there are sets $T'\subseteq T$ and $D'\subseteq D$ that satisfy the same
two conditions for the same set $U$, have gain $|T'|-|D'|\ge g$, and have one of the following properties.
\begin{enumerate}
\item[\textup{(1)}] There is a point $i\in U$ with $|T'\setminus N_Q(i)|=1$.
\item[\textup{(2)}] Every edge in $D'$ has both ends in $T'$, and $|T'\setminus N_Q(i)|\ge2$ for every $i\in U$.
\end{enumerate}
\end{lemma}
\begin{proof}
If (1) holds for $T$ and $D$, there is nothing to prove. Otherwise $|T\setminus N_Q(i)|\ge2$ for all $i\in U$, and we change the two sets
step by step. If an edge in $D$ has no end in $T$, we remove it from $D$. This preserves \eqref{eq:free}, because a path between two
points in $T$ through a common neighbour consists of two edges with an end in $T$. The gain increases. If an edge $yw$ in $D$ has exactly one end $y$
in $T$, we remove the edge from $D$ and the point $y$ from $T$. The gain does not change, and \eqref{eq:free} still holds, since the edge
$yw$ could only serve pairs that contain $y$. The numbers $|T\setminus N_Q(i)|$ decrease by at most one. So \eqref{eq:notrow} remains true. As
soon as one of these numbers is equal to one, we stop with (1). If this does not happen, we end with (2), since $D$ becomes smaller in every
step.
\end{proof}

In the next two lemmas every edge in $D$ has both ends in $T$. Suppose that two points $x$ and $y$ in $T$ have a common neighbour $w\notin U$.
Then $xw$ or $yw$ belongs to $D$ by \eqref{eq:free}, and so $w\in T$. We let $\delta_w$ be the number of edges in $D$ at $w$. For each $w\in T$ at most one
point in $T$ is joined to $w$ by an edge outside $D$, again by \eqref{eq:free}.

\begin{lemma}[Counting all pairs]\label{lem:pairs}
Suppose that \eqref{eq:free} holds and that every edge in $D$ has both ends in $T$. Put $\pi=\sum_{i\in U}\binom{m_i}2$, and let $\nu$ be the
number of pairs of points in $T$ without a common neighbour in $Q$. Then
\begin{align}
 \pi+\nu&\ge\binom g2+(g-2)d,\label{eq:pthree}\\
 2\pi&\ge g(g-2)+(2g-7)d.\label{eq:ptwo}
\end{align}
If $q$ is even, $|A_Q|=q+1$ and $T\ne\varnothing$, then also
\begin{equation}\label{eq:pone}
 \pi\ge\binom{g-1}2+(g-3)d .
\end{equation}
\end{lemma}
\begin{proof}
The number of pairs in $T$ with a common neighbour in $U$ is $\pi$. All other pairs with a common neighbour have one in $T$.
A point $w\in T$ has at most $\delta_w+1$ neighbours in $T$, and so it is the common neighbour of at most
$\binom{\delta_w+1}2=\binom{\delta_w}2+\delta_w$ pairs. The sum of $\delta_w$ over all $w\in T$ is $2d$, and the sum of $\binom{\delta_w}2$ is at most $\binom d2$, since
two edges have at most one common end. Hence
\[
 \binom t2\le\pi+\nu+\binom d2+2d .
\]
Inserting $t=g+d$ gives \eqref{eq:pthree}.

Two points without a common neighbour are adjacent. The edges inside $T$ that are not in $D$ are pairwise disjoint. So
$\nu\le d+\frac t2=\frac12g+\frac32d$, and \eqref{eq:pthree} gives \eqref{eq:ptwo}. If $q$ is even and $|A_Q|=q+1$,
the pairs of points without a common neighbour are the edges of a tree. Then $\nu\le t-1=g+d-1$ for $T\ne\varnothing$, and we obtain \eqref{eq:pone}.
\end{proof}

\begin{lemma}[Counting pairs across a row]\label{lem:crossing}
Suppose that \eqref{eq:free} holds and that every edge in $D$ has both ends in $T$. Let $i\in U$, $m=m_i$ and $b=t-m$. Let $c$ be the number of pairs $(x,y)$ with
$x\in T\setminus M_i$ and $y\in M_i$ that have no common neighbour in $Q$ or have a common neighbour in $U$. Then $bm\le c+2d$, that is,
\begin{equation}\label{eq:crossing}
 (m-2)(b-2)\le c+4-2g .
\end{equation}
\end{lemma}
\begin{proof}
For each of the other $bm-c$ pairs the common neighbour $w$ is in $T$. Fix $w\in T$. It is adjacent to at most one point
$y\in M_i$, since $w\ne i$. If this $y$ exists, let $\beta_w$ be the number of points in $T\setminus M_i$ adjacent to $w$, and otherwise put $\beta_w=0$. Then $w$ is the common
neighbour of at most $\beta_w$ of our pairs. If $\beta_w>0$, then $w$ has at least $\beta_w+1$ neighbours in $T$, and so
$\beta_w\le\delta_w$. Therefore $bm-c\le\sum_w\delta_w=2d$. Inserting $d=m+b-g$ gives \eqref{eq:crossing}.
\end{proof}

These lemmas already show that the gain is bounded for every fixed $s$. We need this in Sections~\ref{sec:sharp} and~\ref{sec:fixed} for all polarity graphs.

\begin{lemma}[The gain is bounded]\label{lem:attach}
Let $Q$ be a polarity graph of any order with any number of absolute points, let $U$ be a set of $s\ge1$ points of $Q$, and let
$D$ and $T$ satisfy \eqref{eq:notrow} and \eqref{eq:free}. Then
\[
 |T|-|D|\le g_s:=\max\bigl\{s+2,\ 1+\sqrt{s^3+s^2+1}\,\bigr\}.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:normal} we may assume that $T$ and $D$ have one of the two properties stated there. In the first case $g\le s+1$ by Lemma~\ref{lem:single}. In the second
case suppose that $g\ge s+3$, and let $i\in U$. In Lemma~\ref{lem:crossing} a point $x\in T\setminus M_i$ lies in at most $s$ of the pairs counted
by $c$. Indeed, by \eqref{eq:oneexception} at most one $y\in M_i$ has no common neighbour with $x$, and for every other point $i'\in U$ at most one $y\in M_i$ is adjacent to $i'$. So $c\le sb$, and \eqref{eq:crossing} gives
\[
 (m_i-s-2)(b-2)\le2(s+2-g)<0 .
\]
Since $b\ge2$, we get $m_i\le s+1$. This holds for all $i\in U$, and so $2\pi\le s\cdot(s+1)s$. Since $g\ge s+3\ge4$, we have $(2g-7)d\ge0$. By \eqref{eq:ptwo} we have
$g(g-2)\le2\pi\le s^3+s^2$, that is, $(g-1)^2\le s^3+s^2+1$.
\end{proof}

\subsection{Overlapping rows}\label{sec:overlap}

From now on $q$ is even and $Q$ has exactly $q+1$ absolute points. We call a point $i\in U$ \emph{active} if $m_i\ge2$. Let $U_1$ be the
set of active points, let $U_0=U\setminus U_1$, and put
\[
 n=|U_1|,\qquad \omega=\sum_{i\in U_1}m_i-t .
\]
We call $\omega$ the \emph{overlap}. It is large if many points in $T$ are adjacent to several active points. But two rows have only one common
position. So a large overlap leaves few common positions for the deleted points themselves, and this limits the saving. The following lemma
makes this precise. It uses nothing about $D$ and holds for all disjoint sets $U$ and $T$.

\begin{lemma}[Overlap and saving]\label{lem:overlap}
Let $Q$ be a polarity graph of even order $q$ with exactly $q+1$ absolute points and with nucleus $o$. Let $U$ and $T$ be disjoint sets of points, and let $|U|=s$ and $|T|=t$. Let
$U_1$, $U_0$, $n$ and $\omega$ be as above, and put $\sigma=\sigma_Q(U)$ and $l=|U\cap A_Q|$.
\begin{enumerate}
\item[\textup{(1)}] We have $\omega\le\binom n2$.
\item[\textup{(2)}] Both $\omega$ and $2\omega-t$ are at most $\binom s2+3s+7-4\sigma$. If $o\notin U$, then
$\omega\le\binom s2+3s+5-4\sigma$. If $o\in U$, then
\begin{equation}\label{eq:overlapall}
 \omega\le\binom s2+3s-3-4\sigma+4l-\binom l2 ,
\end{equation}
and if equality holds here, every ordinary point in $U$ has at least two neighbours in $U$.
\item[\textup{(3)}] Put $\varepsilon=1$ if $o\in U_0$, and $\varepsilon=0$ otherwise. Then
\begin{equation}\label{eq:overlapactive}
 \omega\le\binom n2+n+3(s-n)+2+\varepsilon+2\sigma_Q(U_0)-2\sigma .
\end{equation}
If $s\in\{6,7\}$ and $n=s-2$, then $\omega\le\binom n2+n+12-2\sigma$.
\item[\textup{(4)}] Let $n=4$. If $s=6$ and $\sigma\ge8$, or if $s=7$ and $\sigma\ge10$, then $\omega\le5$.
\end{enumerate}
\end{lemma}
\begin{proof}
For a point $v$ let $\alpha_v$ and $\beta_v$ be the numbers of points $i\in U_1$ and $i\in U$, respectively, whose row contains $v$. Any two rows have exactly one
common position. Hence
\begin{equation}\label{eq:rowpairs}
 \sum_v\binom{\alpha_v}2=\binom n2,\qquad\sum_v\binom{\beta_v}2=\binom s2 ,
\end{equation}
where $v$ runs over all points of $Q$. We also have
\begin{equation}\label{eq:overlapsum}
 \omega=\sum_{v\in T}(\alpha_v-1),\qquad 2\omega-t=\sum_{v\in T}(2\alpha_v-3).
\end{equation}
For every integer $h\ge0$,
\begin{equation}\label{eq:twolines}
 \binom h2\ge h-1,\qquad \binom h2\ge2h-3 ,
\end{equation}
with equality for $h\in\{1,2\}$ in the first case and for $h\in\{2,3\}$ in the second. At the nucleus we know the numbers exactly. The row of $o$ consists of the absolute points, and so $\beta_o=l$ and
$\alpha_o=\lambda$, where $\lambda=|U_1\cap A_Q|$.

(1) By \eqref{eq:overlapsum}, \eqref{eq:twolines} and \eqref{eq:rowpairs}, $\omega\le\sum_{v\in T}\binom{\alpha_v}2\le\binom n2$.

(2) Since $\alpha_v\le\beta_v$, the points in $T$ contribute at least $\omega$ and at least $2\omega-t$ to the second sum in \eqref{eq:rowpairs}. For the points
$u\in U$ we have $\sum_{u\in U}\beta_u=l+2e_Q(U)=2\sigma-l$.

Let $o\in U$. We use $\binom l2$ at $o$ and the second bound in \eqref{eq:twolines} at the other $s-1$ points in $U$. So $U$ contributes at least
\[
 \binom l2+2(2\sigma-2l)-3(s-1).
\]
This gives \eqref{eq:overlapall} for $\omega$ and the same bound for $2\omega-t$. Here $4l-\binom l2\le10$. If \eqref{eq:overlapall} is an equality, then $\beta_x\in\{2,3\}$ for every
$x\in U\setminus\{o\}$. If $x$ is ordinary, $\beta_x$ is the number of its neighbours in $U$.

Let $o\notin U$. Now $U$ contributes at least $2(2\sigma-l)-3s$. If $o\notin T$, the point $o$ contributes $\binom l2$ in addition, and both $\omega$ and $2\omega-t$ are at most
$\binom s2+3s-4\sigma+2l-\binom l2$, where $2l-\binom l2\le3$. If $o\in T$, we replace the contribution of $o$ that we have used in \eqref{eq:overlapsum}, which is at most
$l-1$ for $\omega$ and at most $2l-3$ for $2\omega-t$, by $\binom l2$. So we obtain
\[
 \omega\le\binom s2+3s-4\sigma+3l-1-\binom l2,\qquad 2\omega-t\le\binom s2+3s-4\sigma+4l-3-\binom l2 ,
\]
where $3l-1-\binom l2\le5$ and $4l-3-\binom l2\le7$. This proves (2).

(3) We use the first sum in \eqref{eq:rowpairs}. The points in $T$ contribute at least $\omega$. At the points in $U_1$ we use the first bound in \eqref{eq:twolines}, and at the
points in $U_0$ the second one. We have $\sum_{u\in U_1}\alpha_u=\lambda+2e_Q(U_1)$, and $\sum_{u\in U_0}\alpha_u$ is the number $e_Q(U_0,U_1)$ of edges between $U_0$ and $U_1$. Since
\begin{equation}\label{eq:splitsaving}
 \sigma=\lambda+e_Q(U_1)+e_Q(U_0,U_1)+\sigma_Q(U_0),
\end{equation}
the points in $U$ contribute at least
\[
 \lambda+2e_Q(U_1)-n+2e_Q(U_0,U_1)-3(s-n)=2\sigma-\lambda-2\sigma_Q(U_0)-n-3(s-n).
\]
At $o$ we can do better, because we know the contribution $\binom\lambda2$. If $o\notin U\cup T$, it has not been used yet. If $o\in T\cup U_1$, we have used only $\lambda-1$, and if $o\in U_0$, we have used
only $2\lambda-3$. Therefore
\[
 \omega\le\binom n2+n+3(s-n)+2\sigma_Q(U_0)-2\sigma+\mu ,
\]
where $\mu$ is $\lambda-\binom\lambda2\le1$, or $2\lambda-1-\binom\lambda2\le2$, or $3\lambda-3-\binom\lambda2\le3$ in the three cases. This proves \eqref{eq:overlapactive}.

Let $s\in\{6,7\}$ and $n=s-2$. Then $|U_0|=2$ and $\sigma_Q(U_0)\le2$ by Lemma~\ref{lem:small}. So $2\sigma_Q(U_0)+\varepsilon\le5$, and it is at most $4$ unless $U_0=\{o,a\}$ with an absolute point $a$. It remains
to show that \eqref{eq:overlapactive} is not an equality in this exceptional case. Suppose that it is. Then $3\lambda-3-\binom\lambda2=3$, and so $\lambda\in\{3,4\}$. Moreover, $\alpha_a\ge2$, and $\alpha_u\ge1$ for all
$u\in U_1$. Since $o\notin U_1$ and absolute points are pairwise nonadjacent, $a$ has at least two ordinary neighbours in $U_1$. So $n-\lambda\ge2$, which leaves only $n=5$ and $\lambda=3$. The two
ordinary points in $U_1$ are both adjacent to $a$. Hence they are not adjacent to each other, and $a$ is their only absolute neighbour. So $\alpha_u=0$ for both of them, a contradiction.

(4) By (1) we have $\omega\le6$. Suppose that $\omega=6$. Then equality holds in the proof of (1). So $\alpha_v\in\{1,2\}$ for all $v\in T$, and any two rows of active points have their common position in $T$. Hence
$\alpha_v\le1$ for all $v\notin T$. In particular $\lambda=\alpha_o\le2$, and $\lambda\le1$ if $o\in U$. Summing over $U_1$ and over $U_0$ we find $\lambda+2e_Q(U_1)\le4$ and $e_Q(U_0,U_1)\le s-4$. By
\eqref{eq:splitsaving},
\[
 \sigma\le2+\tfrac12\lambda+(s-4)+\sigma_Q(U_0).
\]
For $s=6$ we have $\sigma_Q(U_0)\le2$, and so $\sigma\le7$. For $s=7$ we have $\sigma_Q(U_0)\le4$, and so $\sigma\le10$. If $\sigma=10$, then $\lambda=2$ and $\sigma_Q(U_0)=4$. By Lemma~\ref{lem:small} the set $U_0$ contains
$o$, and then $\lambda\le1$. This contradiction proves (4).
\end{proof}

\subsection{Proof of the upper bound}\label{sec:localproof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
The last assertion is Lemma~\ref{lem:triangle} with $r=s-1$. Write $\sigma=\sigma_Q(U)$, and suppose that
\[
 \sigma+g\ge2s+2 .
\]
By Lemma~\ref{lem:small} we have $\sigma\le2s-2$, and so $g\ge4$. By Lemma~\ref{lem:normal} we may assume that $T$ and $D$ have one of the two
properties stated there.

\paragraph{Step 1. A single point outside a row.}
Suppose that $T\setminus M_i=\{x\}$ for a point $i\in U$. By Lemma~\ref{lem:single} there is a set $U'\subseteq U$ that consists of $i$ and of $g-2$ further points, each of which is adjacent to $x$ and to a point in $M_i$. Any two
rows of points in $U'$ have their common position in $T$. So every point of $U$ lies in at most one of these rows. Let $R=U\setminus U'$. Then $|R|=s+1-g$, and counting
the positions of these rows in $U$ gives
\begin{equation}\label{eq:singlecount}
 |U'\cap A_Q|+2e_Q(U')+e_Q(U',R)\le s .
\end{equation}
Hence $\sigma\le s+\sigma_Q(R)$. Put $m=s+1-g$. The assumption $\sigma\ge2s+2-g=s+m+1$ shows that $\sigma_Q(R)\ge m+1$. By Lemma~\ref{lem:small} a set of $m\le2$ points saves at most $m$. So $m\ge3$, and $(s,g)$ is $(6,4)$, $(7,4)$ or $(7,5)$.

If $g=4$, then $\sigma=2s-2$. By Lemma~\ref{lem:small}(4) no point outside $U$ has two neighbours in $U$. But $x$ has the $g-2=2$ neighbours in $U'\setminus\{i\}$, a contradiction. Let $(s,g)=(7,5)$. Then $|R|=3$ and
$11\le\sigma\le7+\sigma_Q(R)\le11$. So $\sigma_Q(R)=4$, and $R$ consists of $o$ and two absolute points. Moreover, $e_Q(U')=0$, and equality holds in \eqref{eq:singlecount}. So every point in $U$ lies in exactly one row of a point in $U'$. Since $U'$ contains no edges,
all four points in $U'$ are absolute. But then $o$ lies in all four rows, a contradiction.

From now on every edge in $D$ has both ends in $T$, and $t-m_i\ge2$ for all $i\in U$.

\paragraph{Step 2. The largest saving.}
Let $\sigma=2s-2$ and $s\ge3$. By Lemma~\ref{lem:small}(4) the sets $M_i$ are pairwise disjoint. Choose $i$ maximizing $m_i$, put $m=m_i$, and let $b=t-m$. In Lemma~\ref{lem:crossing} no pair has a common neighbour in
$U$, and so $c\le b$ by \eqref{eq:oneexception}. Now \eqref{eq:crossing} gives $(m-3)(b-2)\le6-2g<0$. Hence $m\le2$, and $2\pi\le\sum_im_i\le t=g+d$. By \eqref{eq:pone},
\[
 g^2-4g+2+(2g-7)d\le0 ,
\]
which is false for $g\ge4$.

Let $s=2$ and $U=\{i,i'\}$ with $m=m_i\ge m_{i'}$, and let $b=t-m$. Suppose first that $\sigma=2$. Then $U$ consists of two absolute points or of an absolute point and a neighbour of it. We claim that again $c\le b$. In view of \eqref{eq:oneexception} this is clear if
$M_i\cap M_{i'}=\varnothing$. Otherwise $i$ and $i'$ are two absolute points, and the intersection is $\{o\}$. A point $x\in M_{i'}\setminus\{o\}$ then lies in only one pair with a common neighbour in $U$, namely $(x,o)$. It is ordinary with
$a_x=i'\notin T$, and so it has a common neighbour with every point in $M_i$. All other points in $T\setminus M_i$ lie in at most one pair counted by $c$. This proves the claim. As before we get $m\le2$, and so $\pi\le2$. But
$\pi\ge3$ by \eqref{eq:pone}. Suppose now that $\sigma\le1$. Then $g\ge5$. We have $c\le2b$, and \eqref{eq:crossing} gives $(m-4)(b-2)\le8-2g<0$. So $m\le3$ and $2\pi\le12$, whereas $2\pi\ge15$ by \eqref{eq:ptwo}.

In all remaining cases $3\le s\le7$, $\sigma\le2s-3$ and $g\ge5$.

\paragraph{Step 3. Upper bounds for the overlap.}
We insert $\sigma\ge2s+2-g$ in Lemma~\ref{lem:overlap}. Part (2) gives
\begin{equation}\label{eq:overlapgain}
 \omega\le4g-15,\qquad2\omega-t\le4g-15\qquad(4\le s\le7).
\end{equation}
In part (3) we have $2\sigma_Q(U_0)+\varepsilon\le2$ if $|U_0|=1$. So we obtain the upper bounds for $\omega$ in the first part of Table~\ref{tab:overlap}. The second part contains lower bounds, which will be proved in Steps~4 and~5. In each column of the table we compare the two parts.

\begin{table}[!ht]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcccc@{}}
\toprule
 & $n=4$ & $n=5$ & $n=6$ & $n=7$\\
\midrule
$s=4$ & $2g-8$ & & & \\
$s=5$ & $2g-7$ & $2g-7$ & & \\
$s=6$ & $2g-6$ & $2g-6$ & $2g-5$ & \\
$s=7$ & & $2g-5$ & $2g-4$ & $2g-2$\\
\midrule
Step 4, some $m_i\ge4$ & $2g-5$ & $2g-4$ & $2g-3$ & $2g-2$\\
Step 5, $g=6$ & $6$ & $8$ & $9$ & $11$\\
Step 5, $g=5$ & $4$ & $6$ & $7$ & $9$\\
\bottomrule
\end{tabular}
\caption{Upper bounds for the overlap $\omega$ in the first part, and lower bounds in the second part. For $s=7$ and $n=4$ we use parts (1) and (4) of Lemma~\ref{lem:overlap} instead.}
\label{tab:overlap}
\end{table}

\paragraph{Step 4. A row with at least four points.}
Choose $i$ maximizing $m_i$, put $m=m_i$, and suppose that $m\ge4$. Put $b=t-m\ge2$. We estimate $c$ in Lemma~\ref{lem:crossing}. At most $b$ pairs have no common neighbour. Suppose that $(x,y)$ has the common neighbour $i'\in U$. Then $i'\ne i$, the point $i'$ is active, $y$ is the unique point in $M_i\cap M_{i'}$, and $x$ is one of the other points in
$M_{i'}$. So for a given $i'$ there are at most $m_{i'}-1$ such pairs, and
\begin{equation}\label{eq:crosscount}
 c\le b+\sum_{i'\in U_1\setminus\{i\}}(m_{i'}-1)=b+(t+\omega-m)-(n-1)=2b+\omega-n+1 .
\end{equation}
Inserting this in \eqref{eq:crossing} we get
\begin{equation}\label{eq:longrow}
 \omega\ge2g+n-9+(m-4)(b-2)\ge2g+n-9 .
\end{equation}
For $n\le3$ this gives $\omega\ge n+1$, whereas $\omega\le\binom n2\le n$. So $n\ge4$. By Table~\ref{tab:overlap} only the pairs $(s,n)=(7,7)$ and $(s,n)=(7,4)$ remain.

\emph{The pair $(7,7)$.} Here equality holds in \eqref{eq:longrow} and in the table. So $\omega=2g-2$ and $(m-4)(b-2)=0$. By \eqref{eq:overlapgain} we have $2g-2\le4g-15$ and $2(2g-2)-t\le4g-15$, and hence
\[
 g\ge7,\qquad t\ge11 .
\]
Let first $b=2$. Then each of the other six sets $M_{i'}$ contains at most two points outside $M_i$, and at most one of them contains both. So at most seven pairs have a common neighbour in $U$, and $c\le2+7$. Now \eqref{eq:crossing} gives $0\le13-2g$, a contradiction. Let
now $m=4$. All $m_j$ are $2$, $3$ or $4$, and so $m_j(m_j-1)\le5m_j-8$. Hence $2\pi\le5(t+\omega)-56=5t+10g-66$. Together with \eqref{eq:ptwo} and $d=t-g$ this gives
\[
 (2g-12)t\le g^2+5g-66 .
\]
For $g=7,8,9$ we obtain $t\le9,9,10$, respectively, a contradiction. If $g\ge10$, then $\sum_jm_j=t+\omega\ge11+18=29$, but the sum is at most $28$.

\emph{The pair $(7,4)$.} By \eqref{eq:longrow} and Lemma~\ref{lem:overlap}(1) we have $2g-5\le\omega\le6$. So $g=5$, and then $\sigma=11$. Lemma~\ref{lem:overlap}(4) gives $\omega\le5$. So $\omega=5$, and equality holds in \eqref{eq:longrow} and in \eqref{eq:crosscount}. This means that every point in $T\setminus M_i$ has a partner in $M_i$
with which it has no common neighbour, and that $M_i$ meets the set $M_{i'}$ for each of the other three active points $i'$.

If $o\notin U$, then $\omega\le21+21+5-44=3$ by Lemma~\ref{lem:overlap}(2). So $o\in U$. Now \eqref{eq:overlapall} says that $5\le-5+4l-\binom l2$. The right side is at most $5$, with equality only for $l\in\{4,5\}$. So equality holds in \eqref{eq:overlapall}, and every ordinary point in $U$ has at least two neighbours in $U$. There are
at most two ordinary points in $U$. So each of them has its absolute neighbour in $U$. It follows that $M_j\cap M_o=\varnothing$ for all $j\in U\setminus\{o\}$. Indeed, the common position of the rows of $j$ and $o$ is $j$ if $j$ is absolute and $a_j$ if $j$ is ordinary, and it lies in $U$. Since $M_i$ meets the sets of the other
active points, we have $i\ne o$, and $o$ is not active. So $T$ contains at most one absolute point.

Let $x\in T\setminus M_i$, and let $y\in M_i$ be a partner without a common neighbour with $x$. Then $x$ or $y$ is absolute. If $y$ were absolute, then $i$ would be ordinary with $a_i=y\in T$, contrary to $a_i\in U$. So $x$ is absolute. This holds for all $b\ge2$ points in $T\setminus M_i$, a contradiction.

\paragraph{Step 5. All rows have at most three points.}
Now $m_i\le3$ for all $i\in U$. Since $\binom m2=2m-3$ for $m\in\{2,3\}$, we have
\begin{equation}\label{eq:shortrows}
 \pi=2(t+\omega)-3n\le t+\omega .
\end{equation}

\emph{Let $g\ge7$.} If $s=3$, then $2\pi\le18$, but $2\pi\ge35$ by \eqref{eq:ptwo}. If $s\ge4$, then \eqref{eq:overlapgain} gives $2\pi\le2t+2\omega\le3t+4g-15$. Inserting this and $t=g+d$ in \eqref{eq:ptwo} we find
\[
 g^2-9g+15+(2g-10)d\le0 ,
\]
which is false for $g\ge7$.

\emph{Let $g=6$.} Then $\pi>0$ by \eqref{eq:ptwo}, and so $n\ge1$. Moreover, \eqref{eq:ptwo} and \eqref{eq:shortrows} give $4\omega\ge6n+d$. Together with $\omega\le\binom n2$ this implies $n\ge4$, and $\omega$ is at least the number in Table~\ref{tab:overlap}. This exceeds the upper bound in the table for all $n\ge5$, and also
for $n=4$ and $s\le5$. If $n=4$ and $s\in\{6,7\}$, then $\sigma\ge2s-4$, and $\omega\le5$ by Lemma~\ref{lem:overlap}(4).

\emph{Let $g=5$.} Then $\sigma=2s-3$ and $t=5+d$. Since $g\ge s+3\ge4$, we have $(2g-7)d\ge0$. By \eqref{eq:ptwo} we have $2\pi\ge15$. So $\pi\ge8$, and hence $n\ge3$. Inserting \eqref{eq:shortrows} in \eqref{eq:pone} and \eqref{eq:pthree} we obtain
\begin{equation}\label{eq:gainfive}
 2\omega\ge3n-4,\qquad \nu\ge3n-2\omega+d .
\end{equation}
The first inequality gives the last line of Table~\ref{tab:overlap}. For $n\ge5$, and for $n=4$ and $s\le5$, it contradicts the upper bounds. So $n=3$, or $n=4$ and $s\in\{6,7\}$.

Let $n=4$. If $s=6$, then $\omega=4$ by the table. If $s=7$, then $\sigma=11$, and $\omega\in\{4,5\}$ by Lemma~\ref{lem:overlap}(4). If $o\notin U$, then Lemma~\ref{lem:overlap}(2) gives $\omega\le2$ for $s=6$ and $\omega\le3$ for $s=7$. So $o\in U$, and \eqref{eq:overlapall} gives
\[
 4l-\binom l2\ge\omega+6\quad(s=6),\qquad 4l-\binom l2\ge\omega+5\quad(s=7).
\]
Hence $l\ge4$ if $s=6$ or $\omega=5$, and $l\ge3$ if $s=7$ and $\omega=4$. Consider the active points among $o$ and the absolute points in $U$, and let $n'$ be their number. Since $s-4$ points in $U$ are not active, $n'\ge l+1-(s-4)$. The sets $M_j$ of these points
are pairwise disjoint, because the common positions of their rows lie in $U$. Since $o\notin T$, the number $\nu$ counts the ordinary points $x\in T$ with $a_x\in T$. None of these points lies in one of the sets $M_j$ just considered, since $M_o$ contains only absolute points, and an
ordinary point in $M_j$ with $j$ absolute has $a_x=j\in U$. So $\nu\le t-2n'$. By \eqref{eq:gainfive} we have $\nu\ge12-2\omega+d=t+7-2\omega$. Therefore $2n'\le2\omega-7$, that is, $n'\le\omega-4$. But $n'\ge3$ for $s=6$ and $\omega=4$, $n'\ge1$ for $s=7$ and $\omega=4$, and
$n'\ge2$ for $s=7$ and $\omega=5$. This is a contradiction in each case.

Let $n=3$. By \eqref{eq:gainfive} and Lemma~\ref{lem:overlap}(1) we have $\omega=3$. So $\pi=2(8+d)-9=7+2d$. Since $8\le\pi\le9$, we get $d=1$ and $t=6$, and \eqref{eq:gainfive} gives $\nu\ge4$. Let $\lambda'$ be the number of absolute points in $T$. The pairs counted by $\nu$ are
edges with exactly one absolute end. Those outside $D$ are pairwise disjoint, and so $\nu\le\lambda'+1$. If $o\notin T$, each of these edges contains an ordinary point $x\in T$ and its absolute neighbour. So $\nu\le6-\lambda'$, and $2\nu\le7$. If $o\in T$, then $o$ is adjacent to all $\lambda'$ absolute points in $T$. At
most one of these edges lies outside $D$, and so $\lambda'\le2$ and $\nu\le3$. Both cases contradict $\nu\ge4$. This completes the proof.
\end{proof}

So the triangle in Figure~\ref{fig:triangle} gives the largest sum of saving and gain. We now return to graphs on $N-r$ vertices.

\section{Extremal numbers and sharp thresholds}\label{sec:sharp}

We combine the reduction to one vertex with the bounds for the gain. First we bound the
number of edges of a graph without a host for every fixed $r$. This gives
the extremal numbers. Then we use the local bound to find the exact threshold for $r\le6$.

\subsection{Extremal numbers for fixed \texorpdfstring{$r$}{r}}\label{sec:extremal}

\begin{proposition}[Graphs without a host]\label{prop:hostless}
For every integer $r\ge1$ there is an integer $K_r\ge0$ such that the following holds for every
even $q$ that is sufficiently large in terms of $r$ and for which $q-1$ is not a square. Every $C_4$-free graph on
$N-r$ vertices that is not isomorphic to a subgraph of a polarity graph of order $q$ has
at most $E-(r+1)k+K_r$ edges.
\end{proposition}
\begin{proof}
Let $g_s$ be the number in Lemma~\ref{lem:attach}. We show that
$K_r=\binom{r+3}2+\lfloor g_{r+1}\rfloor$ has this property. Let $G$ be a graph as in the proposition. We may assume that it has at
least $E-(r+1)k$ edges. So we can apply Proposition~\ref{prop:onevertex} with $K=0$.

Suppose that the second statement of that proposition holds. A set $W$ of $r+2$ labels has
$\sigma_C(W)\le(r+2)+\binom{r+2}2=\binom{r+3}2$, and \eqref{eq:twobound} gives the claim.

Suppose that the first statement holds. We regard $G-p$ as a subgraph of $Q-U$, where $|U|=r+1$. Let $T$ be the
set of neighbours of $p$, and let $D$ be the set of edges of $Q-U$ that are not in $G$. Then \eqref{eq:free} holds,
because $G$ has no four-cycle, and \eqref{eq:notrow} holds, because $G$ has no host. By \eqref{eq:attached},
\begin{equation}\label{eq:attachedgraph}
 e(G)=E-\frac{|A_Q|-k}2-(r+1)k+\sigma_Q(U)+|T|-|D| .
\end{equation}
Here $|A_Q|\ge k$ by Lemma~\ref{lem:nucleus}, $\sigma_Q(U)\le\binom{r+2}2$, and $|T|-|D|\le g_{r+1}$ by
Lemma~\ref{lem:attach}.
\end{proof}

\begin{lemma}[Graphs with a host]\label{lem:hosted}
Let $r\ge1$, and let $q$ be even and sufficiently large in terms of $r$. Let $G$ be a graph on $N-r$
vertices that is isomorphic to a subgraph of a polarity graph of order $q$ and has at least $E-rk$ edges. Then
$G$ is isomorphic to a subgraph of $Q-U$, where $Q$ is a polarity graph of order $q$ with exactly $q+1$ absolute points and $U$ is a set of $r$ points of $Q$.
Moreover,
\[
 e(G)\le E-rk+\sigma_Q(U),
\]
with equality if and only if $G$ is isomorphic to $Q-U$.
\end{lemma}
\begin{proof}
Let $G$ be a subgraph of the polarity graph $Q$, and let $U$ be the set of the $r$ points of $Q$ that are not vertices of $G$.
Then $G\subseteq Q-U$, and \eqref{eq:deletion} gives
\[
 e(G)\le e(Q-U)=E-\frac{|A_Q|-k}2-rk+\sigma_Q(U).
\]
If $|A_Q|\ne k$, then $|A_Q|-k\ge\sqrt q$ by Lemma~\ref{lem:nucleus}. Since $\sigma_Q(U)\le\binom{r+1}2$, the graph $G$ would have fewer than $E-rk$ edges for large $q$. So
$|A_Q|=k$, and the remaining assertions follow.
\end{proof}

\begin{proposition}[Extremal numbers]\label{prop:extremal}
Let $r\ge1$ be fixed, let $q$ be a power of two that is sufficiently large in terms of $r$, and let $s_r(q)$ be the
number in \eqref{eq:saving}. Then
\[
 \ex(N-r,C_4)=E-rk+s_r(q).
\]
A $C_4$-free graph on $N-r$ vertices has this number of edges if and only if it is isomorphic to $Q-U$, where $Q$ is a polarity graph of order
$q$ with exactly $q+1$ absolute points and $U$ is a set of $r$ points of $Q$ with $\sigma_Q(U)=s_r(q)$.
\end{proposition}
\begin{proof}
There are polarity graphs of order $q$ with exactly $q+1$ absolute points. By \eqref{eq:deletion} the graphs $Q-U$ in the proposition have $E-rk+s_r(q)$ edges. Let $G$ be any $C_4$-free graph
on $N-r$ vertices with at least this many edges. Since $s_r(q)\ge0$, this number is larger than
$E-(r+1)k+K_r$ for large $q$, and so $G$ has a host by Proposition~\ref{prop:hostless}. Now Lemma~\ref{lem:hosted} gives $e(G)\le E-rk+\sigma_Q(U)\le E-rk+s_r(q)$ for suitable $Q$ and
$U$. So equality holds throughout, and $G$ is isomorphic to $Q-U$.
\end{proof}

\subsection{The threshold for up to six deleted points}\label{sec:threshold}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Let $1\le r\le6$ and $s=r+1$. So $2\le s\le7$. By Proposition~\ref{prop:extremal} and \eqref{eq:smallsavings},
\[
 \ex(N-1,C_4)=E-k+1=E-q,\qquad \ex(N-r,C_4)=E-rk+2r-2=E-rq+r-2
\]
for $2\le r\le6$. These are the stated extremal numbers.

Lemma~\ref{lem:triangle} gives a $C_4$-free graph on $N-r$ vertices that has no host and has
\[
 L_r=E-(r+1)q+r+2=E-sk+2s+1
\]
edges. Suppose that there is such a graph $G$ with more edges. We apply Proposition~\ref{prop:onevertex} with $K=0$.
If its second statement holds, then $|W|=s+1\le8$, and $\sigma_C(W)\le2s$ by Lemma~\ref{lem:labels}. So \eqref{eq:twobound} gives $e(G)\le E-sk+2s$, a contradiction.
Hence the first statement holds. With $T$ and $D$ as in the proof of Proposition~\ref{prop:hostless}, both \eqref{eq:notrow} and \eqref{eq:free} hold, and $e(G)$ is given by \eqref{eq:attachedgraph}. The sum $\sigma_Q(U)+|T|-|D|$ is bounded above by a constant, since $|U|\le7$ and Lemma~\ref{lem:attach} bounds the gain. If $|A_Q|\ne k$, then $|A_Q|-k\ge\sqrt q$ by Lemma~\ref{lem:nucleus}, and $G$ would have fewer than $E-sk$ edges for large $q$. So $|A_Q|=k$. Now Theorem~\ref{thm:local} gives
$\sigma_Q(U)+|T|-|D|\le2s+1$ and $e(G)\le L_r$, a contradiction. This proves \eqref{eq:hostless}.

There is a graph with $L_r$ edges and without a host, and there is none with more edges. So every $C_4$-free graph on $N-r$ vertices with at least
$\ex(N-r,C_4)-b$ edges has a host if and only if $\ex(N-r,C_4)-b>L_r$. The difference $\ex(N-r,C_4)-L_r$ is $q-3$ for $r=1$ and $q-4$ for $2\le r\le6$. This proves the last assertion.
\end{proof}

\begin{remark}[Other even orders]\label{rem:orders}
We have used that $q$ is a power of two only to know that there is a polarity graph with exactly $q+1$ absolute points and that $q-1$ is not a square. Let $q$ be any sufficiently large even integer for which $q-1$ is not a square, for example a multiple of four, and let $1\le r\le6$. The proof shows that every
$C_4$-free graph on $N-r$ vertices without a host has at most $L_r$ edges. Together with Lemmas~\ref{lem:hosted} and~\ref{lem:small} it also shows that $\ex(N-r,C_4)\le E-rk+s_r$, where $s_1=1$ and $s_r=2r-2$ for $2\le r\le6$.
\end{remark}

\begin{remark}[Other graphs with $L_r$ edges]\label{rem:equality}
For $r=5$ and $r=6$ the graphs in Lemma~\ref{lem:triangle} are not the only ones with $L_r$ edges and without a host. Let $wxy$ and $wzv$ be two triangles of ordinary points with a common vertex $w$. For $r=5$ we delete the six points
$o,w,x,y,a_x,a_y$ and the edge $zv$, and we join a new vertex to $z,v,a_z,a_v,a_w$. The saving is $9$ and the gain is $4$. For $r=6$ we delete one further absolute point different from $a_w,a_z,a_v$. Then the saving is $11$. In both cases the sum of saving and gain
is $2(r+1)+1$. Lemma~\ref{lem:nohost} applies because $v$ is a common neighbour of $z$ and $a_v$. The new vertex has degree five. In Lemma~\ref{lem:triangle} it has degree six. All other vertices have large degree, and so the two graphs are not isomorphic for large $q$. We do not claim that the two
constructions give all graphs with $L_r$ edges and without a host.
\end{remark}

\section{Every fixed number of deletions}\label{sec:fixed}

For more than seven deleted points we do not know the largest sum of saving and gain. The
extremal number needs only that the gain is bounded, and so it is already determined by Proposition~\ref{prop:extremal}.
It remains to show that, for every $r\ge2$, there are graphs without a host that have
at least $\ex(N-r,C_4)-q+4$ edges. We show that a gain of three is always possible without losing anything
in the saving.

\begin{lemma}[Three edges beyond the saving]\label{lem:three}
Let $r\ge1$ be fixed, let $q$ be even and sufficiently large in terms of $r$, and suppose that
there is a polarity graph of order $q$ with exactly $q+1$ absolute points. Then there is a $C_4$-free
graph on $N-r$ vertices with $E-(r+1)k+s_{r+1}(q)+3$ edges that is not isomorphic to a subgraph of a polarity graph of order $q$.
Here $s_{r+1}(q)$ is the largest saving of $r+1$ points, as in \eqref{eq:saving}.
\end{lemma}
\begin{proof}
Let $U$ be a set of $r+1$ points in a polarity graph $Q$ with $|A_Q|=k$ and $\sigma_Q(U)=s_{r+1}(q)$. We delete $U$ and attach a vertex with gain three.

\paragraph{The case $o\in U$.}
Each of the $q^2-1$ ordinary points lies in $q/2$ triangles of ordinary points. So there are $q(q^2-1)/6$ such triangles. At most $q/2$ of them contain a given ordinary point, and at most $q(q-1)/2$ contain a neighbour of a given absolute
point. Hence for large $q$ there is a triangle $x_1x_2x_3$ such that neither its vertices nor their absolute neighbours $a_1,a_2,a_3$ belong to $U$. We delete the three edges of this triangle and join a new vertex to $x_1,x_2,x_3,a_1,a_2,a_3$. The proof of
Lemma~\ref{lem:triangle} shows that there is no four-cycle and no host.

\paragraph{The case that $o\notin U$ and some ordinary point $w\in U$ has its absolute neighbour $c$ outside $U$.}
The point $w$ lies in $q/2$ triangles. Consider a point $u\in U\setminus\{w\}$. If $u$ is ordinary, it is a vertex of at most one of these triangles. If $u$ is absolute, then $u\ne c$, and at most one of the triangles has a vertex with the absolute neighbour $u$, since this vertex is the
common neighbour of $w$ and $u$. So for large $q$ there is a triangle $wzv$ such that $z$, $v$ and their absolute neighbours $f=a_z$ and $h=a_v$ are outside $U$. Put
\[
 T=\{o,c,f,h,z,v\},\qquad D=\{of,oh,zv\}.
\]
We check \eqref{eq:free}. The common neighbour of any two of the points $c,f,h$ is $o$, and of the three edges from $o$ to these points only $oc$ remains. The common neighbour of $o$ and $z$ is $f$, and that of $o$ and $v$ is $h$. Here the edges $of$ and $oh$ have been deleted. The common neighbour of any two
of the points $c,z,v$ is the deleted point $w$. The common neighbour of $f$ and $v$ is $z$, and that of $h$ and $z$ is $v$. Here the edge $zv$ has been deleted. The remaining pairs $oc$, $of$, $oh$, $fz$ and $hv$ are edges of $Q$ with an absolute end, and such pairs have no common neighbour. So there is no four-cycle, and the gain is three. The points $f$ and $v$
have the common neighbour $z$ in $Q-U$, and Lemma~\ref{lem:nohost} shows that there is no host for large $q$.

\paragraph{The remaining case.}
Now $o\notin U$, and the absolute neighbour of every ordinary point in $U$ belongs to $U$. We show that there is also a set that contains $o$ and has the same size and the same saving. Then we are back in the first case. Let $l$ be the number of absolute points in $U$. Suppose that $U$ contains an ordinary point $x$, and replace it by $o$. The point $x$ has one
absolute neighbour in $U$. Its ordinary neighbours in $U$ have different absolute neighbours, because they already have the common neighbour $x$. These absolute neighbours belong to $U$ and are different from $a_x$. So there are at most $l-1$ of them, and $x$ has at most $l$ neighbours in $U$. The nucleus is adjacent to all $l$ absolute points in $U$. So the saving does not decrease, and it cannot increase, since it
was maximal. If all points in $U$ are absolute, we replace one of them by $o$. This changes the saving from $r+1$ to $2r\ge r+1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
The formula for $\ex(N-r,C_4)$ and the description of the extremal graphs are Proposition~\ref{prop:extremal}. Let $K_r$ be the number in Proposition~\ref{prop:hostless}. Since $q=k-1$ and $s_r(q)\ge0$, we have
\begin{equation}\label{eq:shift}
 \ex(N-r,C_4)-q+K_r=E-(r+1)k+s_r(q)+1+K_r>E-(r+1)k+K_r .
\end{equation}
So a $C_4$-free graph on $N-r$ vertices with at least this number of edges has a host.

Let $r\ge2$. Lemma~\ref{lem:three} gives a $C_4$-free graph on $N-r$ vertices without a host. By Lemma~\ref{lem:increment} its number of edges is
\[
 E-(r+1)k+s_{r+1}(q)+3\ge E-(r+1)k+s_r(q)+5=\ex(N-r,C_4)-q+4 .
\]
So the statement fails when $K_r$ is replaced by $4$.
\end{proof}

\begin{remark}[How the threshold changes with the number of deletions]
Let $B_r(q)$ be the largest integer $b$ such that every $C_4$-free graph on $N-r$ vertices with at least $\ex(N-r,C_4)-b$ edges has a host. For large powers of two $q$ we have shown that
\[
 B_1(q)=q-4,\qquad B_r(q)=q-5\quad(2\le r\le6),\qquad q-K_r\le B_r(q)\le q-5\quad(r\ge2\text{ fixed}).
\]
The upper bound $q-5$ is not the exact value for every $r\ge2$. To see this for $r=9$, take two triangles of ordinary points with exactly one common vertex. Their five vertices have five different absolute neighbours, because any two of the vertices have a vertex of the
triangles as a common neighbour. We delete the five vertices, four of these absolute neighbours and $o$. These ten points save $18$, since there are four absolute points, four edges at $o$, four edges between the vertices and their absolute neighbours, and six edges of the triangles. Let $w$ be the deleted vertex whose absolute neighbour
$c$ has not been deleted. As in the proof of Lemma~\ref{lem:three} there is a triangle $wzv$ such that $z$, $v$ and their absolute neighbours $f$ and $h$ have not been deleted. We delete the edge $zv$ and join a new vertex to $c,f,h,z,v$. Since $o$ and $w$ have been deleted, the argument in that proof shows that there is no
four-cycle and no host. The gain is four, and the graph has $E-10k+22$ edges. By Proposition~\ref{prop:extremal} and \eqref{eq:smallsavings} we have $\ex(N-9,C_4)=E-9k+16$. The difference is $k-6=q-5$, and therefore
\begin{equation}\label{eq:nine}
 B_9(q)\le q-6
\end{equation}
for all large powers of two $q$.
\end{remark}

\section{Supersaturation and the exceptional edge at \texorpdfstring{$N-2$}{N-2}}\label{sec:super}

We now add edges to an extremal graph. Recall that the cost of a pair of nonadjacent vertices in a
$C_4$-free graph $P$ is the number of paths of length three between them in $P$. This is the number of
four-cycles that appear when the two vertices are joined. We first show that only the cheapest pairs in the extremal
graphs matter. Then we determine these pairs on $N-1$ and $N-2$ vertices.

\subsection{Graphs with few four-cycles}\label{sec:few}

The following theorem allows us to remove all four-cycles at a small price. The number of vertices is
$N+h$ for a fixed integer $h$, which may be negative.

\begin{theorem}[Removal {\cite[Theorem~3.1]{removal}}]\label{thm:removal}
Fix an integer $h$ and a constant $L>0$. Let $q\to\infty$ through a sequence of even integers, and for each $q$ in the sequence let $H$ be a graph with
$N+h$ vertices and at least $E-Lq$ edges. If $H$ contains $o(q^2)$ four-cycles, then one can delete $o(q)$ edges from $H$ so that no four-cycle remains.
\end{theorem}

We give a self-contained proof in Appendix~\ref{app:removal}.

\begin{lemma}[Adding edges to an extremal graph]\label{lem:added}
Let $r\ge1$ be fixed. There is a constant $c_r>0$ such that the following holds for every sufficiently large power
of two $q$ and every integer $t$ with $1\le t\le c_rq$. Let $G$ be a graph with $N-r$ vertices and $\ex(N-r,C_4)+t$ edges that contains at most $t(q-1)$ four-cycles. Then $G$ arises from an
extremal $C_4$-free graph on $N-r$ vertices by adding $t$ edges.
\end{lemma}
\begin{proof}
If the assertion is false, there are powers of two $q\to\infty$, integers $t\ge1$ with $t=o(q)$, and graphs $G$ for which it fails. The number of four-cycles in $G$ is at most $t(q-1)=o(q^2)$. By Proposition~\ref{prop:extremal},
\[
 e(G)\ge E-rk+t\ge E-(r+1)q
\]
for large $q$. So Theorem~\ref{thm:removal} with $h=-r$ and $L=r+1$ shows that we can delete $o(q)$ edges from $G$ and obtain a $C_4$-free graph $G'$. Since $e(G')\ge\ex(N-r,C_4)-o(q)$, Theorem~\ref{thm:fixed} implies that
$G'$ is contained in $P=Q-U$, where $Q$ is a polarity graph of order $q$ and $|U|=r$.

Let $a$ be the number of edges of $G$ outside $P$, and let $d$ be the number of edges of $P$ that are not in $G$. All edges counted by $a$ have been deleted, and so $a=o(q)$. Since $P$ has no four-cycle,
\[
 \ex(N-r,C_4)+t=e(G)=e(P)+a-d\le\ex(N-r,C_4)+a-d ,
\]
and so $d\le a-t$. Let $xy$ be an edge of $G$ outside $P$. By Lemma~\ref{lem:paths} there are at least $q-1$ pairwise edge-disjoint paths of length three between $x$ and $y$ in $Q$. At most $2r$ of them meet $U$, and at most $d$ of the others contain an edge that is missing in $G$. The remaining
paths form four-cycles in $G$ with $xy$, and $xy$ is their only edge outside $P$. Hence $G$ contains at least $a(q-1-2r-d)$ four-cycles. Write $a=t+i$ with $i\ge0$. If $i\ge1$, then
\begin{align*}
 a(q-1-2r-d)-t(q-1)&\ge(t+i)(q-1-2r-i)-t(q-1)\\
 &=i(q-1)-(t+i)(2r+i)\\
 &\ge i\bigl(q-1-(2r+1)(t+i)\bigr)>0
\end{align*}
for large $q$, because $2r+i\le(2r+1)i$ and $t+i=a=o(q)$. This contradicts the assumption on the number of four-cycles. So $a=t$ and $d=0$, and then $e(P)=\ex(N-r,C_4)$. Thus $G$ arises from the
extremal graph $P$ by adding $t$ edges.
\end{proof}

\subsection{The cheapest pairs}\label{sec:costs}

By Proposition~\ref{prop:extremal} and Lemma~\ref{lem:small} the extremal graphs on $N-1$ and $N-2$ vertices are the graphs $Q-U$ for which $Q$ has exactly $q+1$ absolute points and $U$ consists of one absolute
point, of two absolute points, or of an absolute point and one of its neighbours.

\begin{lemma}[Costs on $N-1$ and $N-2$ vertices]\label{lem:costtwo}
Let $Q$ be a polarity graph of even order $q$ with exactly $q+1$ absolute points and with nucleus $o$. Let $U$ consist of one absolute point, of two absolute points, or of an absolute point and one of its neighbours. Then any two nonadjacent vertices of $Q-U$ are joined by at least
$q-1$ paths of length three in $Q-U$, with the following exception. If $U$ consists of two absolute points and $x$ is an ordinary point with $a_x\notin U$, then $o$ and $x$ are joined by exactly $q-2$ such paths.
\end{lemma}
\begin{proof}
Let $x$ and $y$ be nonadjacent vertices of $Q-U$, and let $z$ be their common neighbour in $Q$. Lemma~\ref{lem:paths} gives the number of paths of length three between them in $Q$, and we have to count those that meet $U$. We write such a path as $x,b,c,y$. If $U$ contains an ordinary point, we call it $w$. Then
$U=\{a_w,w\}$.

\paragraph{Two absolute points.}
Let $x$ and $y$ be absolute. Then $z=o$, and there are $k-2=q-1$ paths in $Q$. The points $b$ and $c$ are ordinary with $a_b=x$ and $a_c=y$, since absolute points are pairwise nonadjacent and $o$ has only absolute neighbours. So $b,c\ne w$, because $a_w\in U$. No path meets $U$.

\paragraph{An absolute and an ordinary point.}
Let $x$ be absolute and $y$ ordinary. Then $a_y\ne x$ and $z$ is ordinary, and there are $k-1=q$ paths in $Q$. Exactly one of them, $x,o,a_y,y$, has an absolute inner vertex, and it is also the only one that contains $o$. On all other paths $b$ is ordinary with $a_b=x\notin U$, and so $b\ne w$. If $U$ contains no ordinary point, at most one path meets $U$. Let $U=\{a_w,w\}$. The point $w$
can only occur in the place of $c$, and so it lies on at most one path. If it does, then $w$ is adjacent to $y$, and hence $a_w\ne a_y$. So $a_w$ lies on no path. In each case at most one path meets $U$, and at least $q-1$ paths remain.

\paragraph{The nucleus and an ordinary point.}
Let $x=o$ and let $y$ be ordinary. Then $z=a_y$, and there are $k-1=q$ paths in $Q$. They are the paths $o,b,c,y$ in which $b$ is an absolute point other than $a_y$ and $c$ is the common neighbour of $b$ and $y$. Here $a_c=b$. So each absolute point of $U$ other than $a_y$ lies on exactly one path. If $U=\{a_w,w\}$, then $w$ can
lie only on the path through $a_w$. Hence at most one path meets $U$, unless $U$ consists of two absolute points different from $a_y$. In this case exactly two paths meet $U$, and $q-2$ remain.

\paragraph{Two ordinary points.}
Let $x$ and $y$ be ordinary. No path contains $o$, since $o$ is adjacent to neither of them. If $z$ is absolute, then $a_x=a_y=z$, and there are $k-1=q$ paths in $Q$. By Lemma~\ref{lem:paths} none of them contains $z$, and so none has an absolute inner vertex. The point $w$ is not a common neighbour of $x$ and $y$, and so it lies on at most one path. At least $q-1$ paths remain.

If $z$ is not absolute, then it is ordinary, and there are $k=q+1$ paths in $Q$. Each absolute point lies on at most one of them. So at most two paths meet $U$ if $U$ contains no ordinary point. Let $U=\{a_w,w\}$. If $w\ne z$, then $w$ also lies on at most one path. If $w=z$, then $w$ lies on at most two paths, and $a_w$ lies on none, because $x$ and $y$
are adjacent to $w$ and so have absolute neighbours different from $a_w$. Again at most two paths meet $U$, and at least $q-1$ remain.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:super}}\label{sec:superproof}

\begin{proof}[Proof of Theorem~\ref{thm:super}]
Let $c=\min\{c_1,c_2,\frac12\}$ with the constants in Lemma~\ref{lem:added}, let $q$ be a sufficiently large power of two, and let $1\le t\le cq$.

\paragraph{Constructions.}
Let $Q$ be a polarity graph of order $q$ with exactly $q+1$ absolute points. Delete one absolute point, and add $t$ pairwise disjoint edges between the $q$ remaining ones. This is possible because $t\le q/2$. By Lemma~\ref{lem:paths} and the first case in the proof of Lemma~\ref{lem:costtwo} each of these pairs has cost exactly $q-1$. A four-cycle that contains two of
the added edges would have two further edges between absolute points, which is impossible. So we obtain exactly $t(q-1)$ four-cycles on $N-1$ vertices.

On $N-2$ vertices we delete two absolute points and choose an ordinary point $x$ such that $a_x$ has not been deleted. We add the edge $ox$ and $t-1$ pairwise disjoint edges between the $q-2$ remaining absolute points other than $a_x$. Again no four-cycle contains two of the edges between absolute points. Suppose that a four-cycle contains
$ox$ and an added edge $bb'$ between absolute points. Then it also contains an edge from $x$ to $b$ or to $b'$, and one of these points is $a_x$, which we have excluded. So there are exactly $(q-2)+(t-1)(q-1)=t(q-1)-1$ four-cycles.

\paragraph{Lower bounds.}
Let $r\in\{1,2\}$, and let $G$ be a graph with $N-r$ vertices and $\ex(N-r,C_4)+t$ edges that has at most $t(q-1)$ four-cycles. By Lemma~\ref{lem:added} it arises from an extremal graph $P=Q-U$ by adding $t$ edges $f_1,\dots,f_t$. Here $Q$ and $U$ are as in Lemma~\ref{lem:costtwo}. Since $P$ has no four-cycle, the number of four-cycles in $G$ is
\begin{equation}\label{eq:costsum}
 \sum_{\nu=1}^t\mathrm{cost}(f_\nu)+\chi ,
\end{equation}
where the costs are taken in $P$ and $\chi$ is the number of four-cycles in $G$ that contain at least two added edges.

Let $r=1$. Then all costs are at least $q-1$. So $G$ has at least $t(q-1)$ four-cycles, and equality holds if and only if all costs are equal to $q-1$ and $\chi=0$.

Let $r=2$. If $U$ does not consist of two absolute points, all costs are again at least $q-1$, and $G$ has at least $t(q-1)$ four-cycles. Suppose that $U$ consists of two absolute points, and let $j$ be the number of added edges of cost $q-2$. By Lemma~\ref{lem:costtwo} they are edges $ox_1,\dots,ox_j$, where the points $x_\nu$ are ordinary and
$a_{x_\nu}\notin U$. Two of these points have a common neighbour $v$ in $Q$. It is not $o$, since $o$ is not adjacent to ordinary points in $Q$, and it does not belong to $U$, since $a_{x_\nu}\notin U$. So $G$ contains the four-cycle $o,x_\nu,v,x_\mu$ with two added edges. Different pairs give different four-cycles, and hence $\chi\ge\binom j2$. Now \eqref{eq:costsum} is at least
\[
 t(q-1)-j+\binom j2\ge t(q-1)-1 .
\]
Equality holds throughout if and only if $j\in\{1,2\}$, the other $t-j$ costs are equal to $q-1$, and $\chi=\binom j2$. Since the constructions show that the two bounds are attained, this proves the formulas for $h(N-1,t)$ and $h(N-2,t)$ and the description of the graphs that attain them.
\end{proof}

\subsection{More deleted points}\label{sec:more}

The difference between $N-1$ and $N-2$ vertices comes from the nucleus $o$. It is still present after we have deleted two absolute points, and each of these points removes one path between $o$ and an ordinary point with a different absolute neighbour. For $3\le r\le6$ every extremal graph on $N-r$ vertices has lost the nucleus, and the exceptional pairs disappear.

\begin{proposition}[Three to six deleted points]\label{prop:more}
There is an absolute constant $c'>0$ such that, for every sufficiently large power of two $q$, every integer $r$ with $3\le r\le6$ and every integer $t$ with $1\le t\le c'q$,
\[
 h(N-r,t)=t(q-1).
\]
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:extremal} and Lemma~\ref{lem:small} the extremal graphs on $N-r$ vertices are the graphs $P=Q-U$ for which $Q$ has exactly $q+1$ absolute points and $U$ consists of $o$ and $r-1$ absolute points. We claim that any two nonadjacent vertices $x$ and $y$ of $P$ have cost at least $q-1$. We use the number of paths in $Q$ from Lemma~\ref{lem:paths} and count the paths that meet
$U$ as in the proof of Lemma~\ref{lem:costtwo}. If $x$ and $y$ are absolute, there are $q-1$ paths, and none of them meets $U$. If $x$ is absolute and $y$ is ordinary, there are $q$ paths, and only $x,o,a_y,y$ meets $U$. Let $x$ and $y$ be ordinary. Then no path contains $o$, and an absolute inner vertex must be $a_x$ or $a_y$. If these two points are equal, there are $q$ paths, and none of
them has an absolute inner vertex. If they are different, there are $q+1$ paths, and each of the points $a_x$ and $a_y$ lies on at most one of them. This proves the claim.

Let $1\le t\le c'q$, where $c'$ is the smallest of the constants $c_3,\dots,c_6$ in Lemma~\ref{lem:added} and $\frac13$. By Lemma~\ref{lem:added} a graph with $N-r$ vertices, $\ex(N-r,C_4)+t$ edges and at most $t(q-1)$ four-cycles arises from an extremal graph by adding $t$ edges. So it has at least $t(q-1)$ four-cycles. This number is attained by adding $t$ pairwise disjoint edges between
the $q+2-r$ remaining absolute points, as in the proof of Theorem~\ref{thm:super}.
\end{proof}

The formula does not continue to $N-7$ vertices. By Lemma~\ref{lem:small} one of the extremal graphs there arises by deleting $o$, a triangle $x_1x_2x_3$ of ordinary points and their absolute neighbours. Let $y$ be a remaining ordinary neighbour of $x_1$, and let $a\ne a_y$ be a remaining absolute point. In $Q$ there are $q$ paths of length three between $a$ and $y$. At least two of them meet deleted points, namely
$a,o,a_y,y$ and the path $a,u,x_1,y$, where $u$ is the common neighbour of $a$ and $x_1$. So the pair $ay$ has cost at most $q-2$, and
\begin{equation}\label{eq:sevencost}
 h(N-7,1)\le q-2
\end{equation}
for all large powers of two $q$.

\section{Questions}\label{sec:questions}

Recall that $B_r(q)$ is the largest integer $b$ such that every $C_4$-free graph on $N-r$
vertices with at least $\ex(N-r,C_4)-b$ edges has a host.

\paragraph{The full range of supersaturation.}
Theorem~\ref{thm:super} gives the minimum number of four-cycles for
$t\le cq$ with a constant $c$ that we do not compute. On $N-1$ vertices a
natural end of the range is known. Sun proved that we can add $t$ edges to an
extremal graph so that exactly $t(q-1)$ four-cycles appear when $1\le t\le 3q/2-2$, and that every
choice of $t$ edges creates more when $t>3q/2-2$ \cite[Corollary~4.3]{sun}. This suggests a precise version of \cite[Question~12.2]{sun}.

\begin{question}\label{qu:range}
Is $h(N-1,t)=t(q-1)$ for all sufficiently large powers of two $q$ and all
$1\le t\le 3q/2-2$? For which $t$ is $h(N-2,t)=t(q-1)-1$?
\end{question}

On $N-2$ vertices the construction in Section~\ref{sec:superproof} uses
$t\le q/2$ edges. Our proof stops earlier for two reasons. The removal
theorem applies to graphs with $o(q^2)$ four-cycles, whereas
$t(q-1)$ has order $q^2$ as soon as $t$ is a fixed proportion of $q$.
Moreover, if $a$ edges lie outside a host on $N-1$ vertices, counting
paths gives at least $a(q-1-a+t)$ four-cycles \cite[(18)]{sun}. For
$a>t$ this is at least $t(q-1)$ only if $a\le q-1$. A graph with more edges
outside every host has to be treated in another way. On $N$ vertices the
corresponding problem was solved up to $t=q/2$, where a matching on the
absolute points is exhausted, by finding $O(q)$ vertices that meet every
pair with at least two common neighbours \cite{plane}. We do not
know a statement of this kind for $N-1$ vertices and $t$ beyond $q/2$.

\paragraph{The next thresholds.}
For large powers of two $q$ we know that $B_r(q)=q-5$ when $2\le r\le6$, that
$B_r(q)\le q-5$ for every fixed $r\ge2$, and that $B_9(q)\le q-6$
(Section~\ref{sec:fixed}). The first open cases are $r=7$ and $r=8$.

\begin{question}\label{qu:next}
Is $B_7(q)=q-5$, and is $B_8(q)=q-5$, for all large powers of two $q$?
\end{question}

Both would follow from a local bound for eight and nine deleted points. For a power of two $q$ let
$v_s(q)$ be the largest value of $\sigma_Q(U)+|T|-|D|$ over all polarity graphs $Q$ of
order $q$ with exactly $q+1$ absolute points and all sets $U$, $D$ and $T$ with $|U|=s$ that satisfy
\eqref{eq:notrow} and \eqref{eq:free}. If $q$ is large in terms of $s$, then $v_s(q)=2s+1$ for
$2\le s\le7$ by Theorem~\ref{thm:local}, and $v_s(q)\ge2s+1$ for every $s\ge2$ by Lemma~\ref{lem:triangle}.
If $r\le8$, the second case of Proposition~\ref{prop:onevertex} concerns at most ten labels. By
Lemma~\ref{lem:labels} they save at most $2r+3\le v_{r+1}(q)$. So the proof of Theorem~\ref{thm:sharp}
shows that
\[
 B_r(q)\ge q+s_r(q)-v_{r+1}(q)\qquad(1\le r\le8)
\]
for large powers of two $q$. Since $s_7(q)=12$ and $s_8(q)=14$,
it suffices for the two parts respectively to show that $v_8(q)=17$
and $v_9(q)=19$ for all sufficiently large powers of two $q$.
Our proof for at most seven points uses that the optimal sets have pairwise disjoint neighbourhoods
outside the set (Lemma~\ref{lem:small}(4)). This is no longer true for eight and nine points. Take the nucleus, a triangle of
ordinary points, their absolute neighbours, and one or two further absolute points. These sets have the largest savings,
$14$ and $16$, but a vertex of the triangle and a further absolute point have a common neighbour outside the
set.

\paragraph{The growth of the saving.}
Theorem~\ref{thm:fixed} reduces $\ex(N-r,C_4)$ to the number $s_r(q)$.
Let $r=m^2+m+1$ and $q=m^a$ for a power of two $m$ and an integer $a\ge1$. The polarity of
$\mathrm{PG}(2,q)$ given by the ordinary dot product preserves the
subplane $\mathrm{PG}(2,m)$ and has $m+1$ absolute points in it. Taking
$U$ to be this subplane, we obtain
\[
 s_r(q)\ge\tfrac12m(m+1)^2+m+1=\bigl(\tfrac12+o(1)\bigr)r^{3/2}
 \qquad(m\to\infty).
\]
The leading constant $1/2$ is sharp along these examples. Two rows of the incidence matrix have one common
position, and so counting pairs in the rows belonging to a set $U$ of $r$
points shows that $2e_Q(U)+|U\cap A_Q|\le\frac r2(1+\sqrt{4r-3})$. Hence
$s_r(q)\le\bigl(\frac12+o(1)\bigr)r^{3/2}$ as $r\to\infty$, for all $q$.

\begin{question}\label{qu:saving}
For fixed $r$, how large can $s_r(2^p)$ be as $p$ tends to infinity
through the primes? Here the maximum allows all the planes and
polarities in \eqref{eq:saving}.
\end{question}

The field with $2^p$ elements has no proper subfield except $\mathbb F_2$,
so the field planes $\mathrm{PG}(2,q)$ do not contain the coordinate
subplanes used above when $m>2$. Tait and Timmons \cite[Theorem~1.1]{tt}
found dense sets of points in every polarity graph of a plane with an
oval. Their sets of about $r$ points span about $2r+r^2/(2q)$ edges, so
the gain over $2r$ is negligible when $r$ is fixed. Our proof of the formula for $\ex(N-r,C_4)$
uses only that $s_r(q)$ is bounded for fixed $r$, and so it gives no information about this question.

\paragraph{Odd order.}
For every prime power $q$ one has $\ex(N-1,C_4)=E-q$. The upper bound is
due to Firke, Kosek, Nash and Williford for even $q$ \cite{fknw} and to
Russell in general \cite{russell}. On $N$ vertices the sharp bound
$E-q+3$ for containment in a polarity graph also holds for all large
prime powers $q$ with $\ex(N+1,C_4)=E+2$ \cite[Theorem~1.4]{onevertex}.

\begin{question}\label{qu:odd}
For all large odd prime powers $q$, does every extremal graph
on $N-1$ vertices have a host? More generally, what is $B_1(q)$?
\end{question}

Our proof uses even order in two ways. If $q$ is even and there are exactly $q+1$ absolute points, then
they have a common neighbour. The construction in Figure~\ref{fig:triangle}
deletes this point and so separates all absolute points at once. In a
polarity graph of odd order with $q+1$ absolute points, every other point
has either no or two absolute neighbours. This follows from the two counts
in the proof of Lemma~\ref{lem:nucleus}, because the number of absolute
neighbours is now even. So a separate point would have to be deleted for
every pair of absolute points. Secondly, the traces depend on the order. The
proof of Proposition~\ref{prop:trace} begins with a parity argument for
even $q$. For large $q$ a nonsquare $q-1$ rules out $\cM_1(q)$.
Even when $q-1$ is a square there are further arithmetic obstructions
\cite[Remark~3.3]{onevertex}.

\paragraph{Explicit orders.}
The condition that $q$ is large cannot simply be omitted from
Theorem~\ref{thm:fixed}. Let $q=4$ and $r=2$. Lemma~\ref{lem:triangle} gives a $C_4$-free graph
on $19$ vertices with $E-3q+4=42$ edges. This is also the number $E-2(q+1)+s_2(q)$ in the theorem. But the new vertex has degree six, whereas
the degrees in a polarity graph of order four are at most five. So the graph has no host. Hence the formula for the extremal number and the description of the extremal graphs cannot both hold in this case.

\begin{question}\label{qu:explicit}
From which power of two on does Theorem~\ref{thm:sharp} hold? Can one
prove an explicit bound of the form $q\ge q_0$ in which $q_0$ is small
enough to check the remaining orders?
\end{question}

For $r=1$ Sun's theorem is explicit, but for deficits up to $b$ it
requires $q$ to be of order $b^4$ \cite[Theorem~1.5]{sun}. Our reduction
in Section~\ref{sec:reduction} applies to all deficits below $q$. Its constants have not been computed, and they would be enormous, because they
come from the completion theorem. The local bound in Theorem~\ref{thm:local}
holds for every even order.

\clearpage
\appendix
\section{Removing four-cycles at a fixed offset}\label{app:removal}
We prove Theorem~\ref{thm:removal} for every fixed integer $h$, including
the case $h=-r$ used in Section~\ref{sec:super}. The proof adapts
the signed counts and deletion argument of the earlier manuscript
\cite[Section~3 and Appendix~A]{removal}. We include the details because
the finite argument in \cite{plane} concerns $h=0$.

The key is to find a small set meeting every pair with at least two
common neighbors. Every four-cycle then has an edge inside the set.
At first the set may still span too many edges. We delete a carefully
chosen subset of its edges and repeat the construction with fewer cycles.

\subsection{Signed counts}
For signed codegrees, the commutator identity and the count of
opposite pairs, see Sun \cite[equations~(7), (9), (10) and (23)]{sun}.
Fix $h$ and $L$ as in the theorem. Write $v=N+h$, $k=q+1$ and
$E=qk^2/2$. Throughout the proof $H$ denotes the current graph
on the original $v$ vertices, and $M$ counts its unoriented
four-cycles, not necessarily induced. We first give uniform bounds
for $e(H)\ge E-(L+1)q$ and $M\le q^2$.

Write $A$ for the current adjacency matrix, $N(i)$ for the
neighborhood of $i$ and $d_i$ for its degree. Define the signed
degree deficits $f_i=k-d_i$, their sum $F=\sum f_i$, and the
neighbor sums $c=Af$ and $c^+=Af^+$, where $f_i^+=\max(f_i,0)$.
Thus $c^+$ sums only the positive deficits. Write $\one$ for the
all-ones vector and use the same symbol with subscripts for
indicators. Matrix sums over $i,j$ count ordered pairs.
We say that $i$ sees $j$ when $A_{ij}=1$. A vertex, or the label
of its row, sees a set if it sees at least one of its members.
For distinct labels $i,j$ let $a_{ij}=|N(i)\cap N(j)|$,
$U_{ij}=\one_{a_{ij}=0}$, $R_{ij}=(a_{ij}-1)^+$, with $U,R$
zero on the diagonal. Here $u^+=\max(u,0)$ and $R$ is the matrix of excess codegrees,
so its positive entries mark exactly the repeated pairs.
The repeated weight of a row or a block is the sum of its entries
in $R$, over ordered pairs. Both $U_{ij}$ and $R_{ij}$ are defined
by the codegree alone, regardless of whether $ij$ is an edge.
We call $\{i,j\}$ a \emph{$U$-pair} when $U_{ij}=1$ and say that
$i$ and $j$ are $U$-partners. A cover of $U$ meets all $U$-pairs.
An unqualified cover is a vertex set meeting all repeated pairs.
We call $i,j$ repeated partners, or $R$-partners, when $R_{ij}>0$.
Let $\epsilon_i=\sum_j R_{ij}$, $D_i=\{j:U_{ij}=1\}$ and
$u_i=|D_i|=\sum_j U_{ij}$. Off the diagonal $Y_{ij}=1-a_{ij}$
is one for a $U$-pair, zero for a pair with one common neighbor,
and $-R_{ij}$ for a repeated pair.
With $J$ the all-ones matrix, the identities
\begin{align}
 Y&=qI+J-A^2=\operatorname{diag} f+U-R,\qquad
 |D_i|=h+qf_i+c_i+\epsilon_i, \label{signedy}\\
 \sum_{ij}(R_{ij}^2+R_{ij})&=8M,\qquad
 \|Y\|_F^2=hv+(2q+1)F+8M \label{signedf}
\end{align}
follow from the row sums and the count of ordered opposite pairs.
Indeed, every four-cycle contributes two opposite pairs in
both orders, so $\sum_{i\ne j}\binom{a_{ij}}{2}=4M$. Also
$\sum_j(A^2)_{ij}=kd_i-c_i$. In the last formula use $\sum c_i=kF-\sum f_i^2$.
Since $A$ commutes with $A^2$, we also have
\begin{equation}\label{signedcomm}
 YA-AY=JA-AJ,\qquad (YA-AY)_{ij}=f_i-f_j.
\end{equation}
The estimates through \eqref{massl} use only $M=O(q^2)$ in addition
to the edge and order hypotheses. Since $F=kv-2e(H)$ and $kN=2E+k$, the edge bound gives
$F\le k(1+h)+2(L+1)q=O(q)$,
while nonnegativity in \eqref{signedf} gives $F\ge-O(q)$.
Thus $\|Y\|_F=O(q)$ and $\|f\|_2\le\|Y\|_F$ since $f$ is its diagonal.
For any real vector $g$, the identity $A^2=qI+J-Y$ gives
\[
 \|Ag\|_2^2=\left(\sum_i g_i\right)^2+q\|g\|_2^2-g^{\mathsf T}Yg.
\]
Bounding the last term in absolute value by $\|Y\|_F\|g\|_2^2$ gives
\begin{equation}\label{spectrum}
 \|Ag\|_2^2\le\left(\sum_i g_i\right)^2+O(q)\|g\|_2^2 .
\end{equation}
Thus $\|c\|_2^2=O(q^3)$. Put $b=\sum_{f_i<0}|f_i|$.
There are at most $b$ such labels and \eqref{signedy} gives
\[
 (q-|h|)b\le \sqrt b\,\|c\|_2+8M .
\]
It follows that $b=O(q)$, hence
\begin{equation}\label{massl}
 \sum_i |f_i|=O(q).
\end{equation}

\subsection{The deletion scheme}
Now suppose that initially $e(H)\ge E-Lq$ and $M=o(q^2)$.
We retain at least $E-(L+1)q$ edges throughout.
If the theorem fails, there is a sequence along which every set of
edges meeting all four-cycles has size at least $\varepsilon q$ for some
fixed $\varepsilon>0$. It therefore suffices to prove the conclusion on
a subsequence of any given sequence.

Both opposite pairs of every four-cycle are repeated, so a cover $S$ meets both.
Choosing one vertex from each pair gives an edge of that cycle
in $H[S]$. The first count
constructs such an $S$. When there are many cycles, even this set
may have too many internal edges to delete at once. A second count
lets us delete only some of them and repeat with fewer cycles.

\subsection{Preparing a deletion step}

We need a lower degree bound to control the weight of a single
neighbor in the next count. By \eqref{massl} only boundedly many
vertices have degree below $q/2$.
Pass to a subsequence on which their number is constant.
Arrange their degrees divided by $q$ in
increasing order and pass to a further subsequence on which they converge. Isolate the vertices with limit zero
by deleting $o(q)$ edges. We may therefore suppose that every
nonisolated vertex has degree at least $2\eta q$ for a fixed
$0<\eta<1/8$. Isolated vertices play no role in incidences.
While performing the rest of the proof we maintain degree at least
$\eta q$ at the other vertices. This will follow from a bound of $o(q)$
on the sum of all deletion costs. Constants may now also depend on $\eta$.

\subsection{A small set meeting every repeated pair}

We describe one step starting with $M_0=o(q^2)$ four-cycles. Put
\[
 \rho=\max\{q^{-1/3},\sqrt{M_0}/q\},\qquad
 \theta=\eta/100,\qquad P=\sqrt{\rho}\,q.
\]
Two preliminary deletions will control individual contributions.
The first bounds the number of cycles through one edge, the second
the number of neighbors of very large deficit at a vertex.
Delete every edge lying on at least $\theta q$ cycles of the input
to this step. At most $4M_0/(\theta q)$ edges are deleted.
Take the set $J_0$ of nonisolated labels with $f_i^+>P$ after
these deletions, so $|J_0|=O(1/\sqrt{\rho})$ by \eqref{massl}.
For each vertex retain at most one of its edges to $J_0$ by
deleting the others. The union of the deletions requested at the
vertices suffices. Their number is at most
\[
 \sum_{\{i,j\}\subseteq J_0} a_{ij}
   \le \binom{|J_0|}{2}+O(|J_0|\sqrt{M_0})
   = O(\rho^{1/2}q)
\]
by Cauchy--Schwarz and \eqref{signedf}. This estimate uses
$\rho\ge q^{-1/3}$. A vertex outside $J_0$ loses at most $|J_0|$ edges
in this operation. In the resulting graph every row sees at most one
neighbor in $J_0$, and every other neighbor has $f_i^+\le 2P$.
From here until the last deletion of the step, all symbols including
$A,f,R,M$ refer to this resulting graph. In particular $M\le M_0$.

We claim there is a set $S$ of size
\begin{equation}\label{smallset}
 s=|S|=O(\rho^{3/2}q)
\end{equation}
containing at least one end of each pair with $R_{vw}>0$.
First include all vertices satisfying any of the following conditions,
where $d=\theta\sqrt q$ and $g_i=\min(f_i^+,d+1)$:
\begin{equation}\label{firstset}
 |f_i|>d,\qquad \epsilon_i>\theta q,\qquad
 (Ag)_i>\theta q,\qquad c_i^+>(1-\eta/2)q .
\end{equation}
The first three sets have total size $O(\sqrt q+M_0/q)$ by
\eqref{massl}, \eqref{signedf}, \eqref{spectrum} and
$\|g\|_2^2\le(d+1)\sum f_i^+$. For the last set, give weight
$p_i=f_i^+$ to nonisolated vertices outside $J_0$ and zero weight
elsewhere. Since the one possible neighbor in $J_0$ contributes at most
$k-\eta q$, a member of that set has $(Ap)_i\ge\eta q/3$ for large $q$.
As $\max p_i\le 2P=o(q)$, the sum of $p_xp_y$ over ordered pairs
of distinct neighbors is then at least $\eta^2q^2/18$ at this vertex.
Over all vertices it is at most
\[
 \sum_{x\ne y}p_xp_y a_{xy}
 \le \left(\sum p_i\right)^2+\|R\|_F\|p\|_2^2
 =O(q^2+\sqrt{M_0}\,Pq).
\]
Thus \eqref{smallset} holds so far, since $\sqrt q\le \rho^{3/2}q$.

\paragraph{Retaining the middle index.}
We must cover the repeated pairs whose endpoints escaped all four
tests in \eqref{firstset}. Each such pair $v,w$ will force a large
sum of excess codegrees between $N(v)$ and $N(w)$. Keep an intermediate label $x\in N(w)$
fixed before summing over the neighborhood. From \eqref{signedcomm} we have the exact identity
\begin{equation}\label{outerwalk}
 |D_v\cap N(x)|=(1-A_{vx})(f_v-f_x)
       +(AU)_{vx}+(RA)_{vx}-(AR)_{vx}.
\end{equation}
Let $v,w$ both lie outside the sets in \eqref{firstset}, with
$r=R_{vw}\ge1$. For $x\in N(w)$ we have $(RA)_{vx}\ge r$ and
\[
 |D_v\cap N(x)|\ge
 f_v+r-rg_x-A_{vx}f_v^+-(AR)_{vx}.
\]
Indeed, for $A_{vx}=1$ discard the degree term. For $A_{vx}=0$
use \eqref{outerwalk} when $g_x=f_x^+$, and otherwise
$f_v+r-r(d+1)\le0$.
The sum of the left sides over these $x$ is at most
$|D_v|+\epsilon_w$, since $w\notin D_v$.
Substitution of \eqref{signedy} gives
\[
 d_w r\le h+c_v^++\epsilon_v+\epsilon_w
 +(f_w-1)f_v + r(Ag)_w+(r+1)f_v^+ +(ARA)_{vw}.
\]
Here $d_w=k-f_w$, and $d$ without a subscript is the threshold above.
The exclusions \eqref{firstset}, with $d^2=\theta^2q$, imply
\begin{equation}\label{aracost}
 (ARA)_{vw}\ge \eta qr/4 .
\end{equation}

Different pairs can charge the same entry of $R$ in
\eqref{aracost}. To bound that overlap it suffices to work with
disjoint pairs, since the endpoints of a maximal matching meet all
remaining pairs. Take a maximal matching of repeated pairs outside the four sets, written
$(v_i,w_i)$ for $1\le i\le m$. Put
$B_{xy}=\#\{i:x\in N(v_i),\ y\in N(w_i)\}$. Then
\[
 \sum_{x,y}\binom{B_{xy}}2
  =\sum_{i<j}a_{v_i v_j}a_{w_i w_j}=O(m^2+M_0).
\]
Indeed the endpoints in either list are distinct, and
$a_{xy}^2\le2+2R_{xy}^2$ for $x\ne y$.
Thus $\|(B-1)^+\|_F=O(m+\sqrt{M_0})$, with the positive part
taken entrywise. By \eqref{aracost},
\[
 \eta qm/4\le\sum_{xy}R_{xy}B_{xy}
    =O(M_0+m\sqrt{M_0}).
\]
Since $\sqrt{M_0}=o(q)$, we have $m=O(M_0/q)$. Add the matched
endpoints to $S$. Maximality proves the claim.

In particular any pair of distinct vertices has at most one common
neighbor outside $S$, since two such neighbors would themselves form
a repeated pair. Each four-cycle has at least two adjacent vertices
in $S$, one from each opposite pair. Moreover each of its vertices
in $S$ is incident with an edge of that cycle internal to $S$.

\subsection{A second count using exclusive neighbors}

In the first count the term $(AR)_{vx}$ led to a global estimate
on a matching. We now need a bound for individual repeated pairs.
For $w\in S$ we restrict the sum to neighbors that see no other
member of $S$. This makes the same term count cycles through
specified edges, to which the first preliminary deletion applies.
Write $B_0=V(H)\setminus S$ and
\[
 X_w=\{x\in B_0:N(x)\cap S=\{w\}\}\qquad(w\in S).
\]
The $X_w$ are pairwise disjoint. At most $s$ neighbors of $w$ lie
inside $S$ and at most $s-1$ outside it see another member of $S$,
by the common-neighbor property above. Hence
\begin{equation}\label{exclusive}
 |N(w)|-2s\le |X_w|\le |N(w)|.
\end{equation}
Call $w\in S$ good if $|f_w|\le\theta q$ and
$\sum_{x\in X_w} f_x^+\le\theta q$.
All but $O(1)$ members are good by disjointness and \eqref{massl}.

Let $w$ be good and $v$ any vertex with $r=R_{vw}>0$.
In \eqref{outerwalk} sum only over $x\in X_w$.
The sum on the left is at most $|D_v|$, since $w\notin D_v$ and
every other label shares at most one neighbor outside $S$ with $w$.
To estimate the negative term, if $z\in N(v)$ has $R_{zx}>0$, then
$z\in S$. Since $x$ sees only $w$ in $S$ and at most one common
neighbor is outside $S$, we must have $z\in N(w)$ and $R_{zx}=1$.
The two common neighbors of $z,x$ yield a four-cycle through the
edge $wz$, with $x$ the other neighbor of $w$ on the cycle.
For each fixed $z$ there are at most $\theta q$ such choices of $x$.
There are at most $r+1$ choices of $z\in N(v)\cap N(w)$.
Consequently
\begin{align}
 |X_w|\,r
 &\le h+c_v^++\epsilon_v+(q-|X_w|) f_v
       +\theta q+(r+1)(f_v^++\theta q).
 \label{exclusivecost}
\end{align}
Here the contribution from $f_x$ was bounded using goodness.
Note that $|X_w|\ge(1-2\theta)q$ for large $q$.

If $v\in B_0$ then \eqref{firstset} excludes
$c_v^+>(1-\eta/2)q$, $\epsilon_v>\theta q$ and $|f_v|>d$.
Using \eqref{exclusive} in \eqref{exclusivecost} gives
\[
 \eta q R_{vw}/4\le (1+2s+|f_w|)|f_v|.
\]
Hence, for every good $w$,
\begin{equation}\label{externalcost}
 \sum_{v\in B_0}R_{wv}=O(1+s+|f_w|).
\end{equation}

This controls the excess from a good vertex to the outside of $S$.
For pairs inside $S$ we need a sum of squares, since both common
neighbors can lie in $S$. Now suppose $v,w$ are both good. Put $b_v=\sum_{y\in S}R_{vy}$.
By \eqref{externalcost}, $c_v^++\epsilon_v\le O(q)+b_v$.
Absorbing the terms linear in $r$ in \eqref{exclusivecost} gives
\begin{equation}\label{internalcost}
 q R_{vw}=O\big(q+b_v+(1+s+|f_w|)|f_v|\big).
\end{equation}
For $v,w$ good, combine \eqref{internalcost} with its transpose
and use $\min\{|f_v|,|f_w|\}^2\le |f_v f_w|$. This gives
\begin{equation}\label{pairwise}
 q^2 R_{vw}^2=O\left(q^2+b_v^2+b_w^2+
               s^2|f_vf_w|+f_v^2 f_w^2\right).
\end{equation}
In this form a single global estimate controls both row sums.
Cauchy--Schwarz gives $\sum_{v\in S}b_v^2\le 8sM_0$.

\paragraph{Reducing the number of cycles.}
Let $T=\rho^{5/4}q$ and let $I$ consist of the good $v\in S$
with $|f_v|\le T$. Remove the edges internal to $S$ having at least
one endpoint in $S\setminus I$. This costs
$O(s+sq/T)=O(\rho^{1/4}q)$ edges by \eqref{massl}.
Only vertices of $I$ can now occur on a cycle as members of $S$.
By \eqref{pairwise},
\begin{equation}\label{rnorm}
 \sum_{v,w\in I} R_{vw}^2=O(s^2+T^2).
\end{equation}
Indeed $\sum_{v\in I} f_v^2\le T\sum |f_v|=O(Tq)$,
and the two row-sum terms contribute $O(s^2M_0/q^2)=O(s^2)$.

Each surviving cycle with at least three vertices in $S$ has an
opposite pair in $I$. There are $O(s^2+T^2)$ such cycles by
\eqref{rnorm} and $\binom{1+r}{2}\le r^2$ for integral $r\ge1$.
In a cycle with exactly two members of $S$ they are adjacent.
For an opposite pair $v\in I$, $x\in B_0$ in such a cycle, one of
the common neighbors must belong to $B_0$. There is at most one
such neighbor. Thus at most $R_{vx}$ cycles of this kind can use
that pair. By \eqref{externalcost} and \eqref{massl} their total is
$O(s^2+q)$. We used the pre-deletion codegrees throughout.
The new number $M_1$ of cycles satisfies
\begin{equation}\label{reduction}
 M_1=O(s^2+T^2+q)=O(\rho^{5/2}q^2).
\end{equation}

\subsection{Summing the costs}

The reduction in \eqref{reduction} is useful until the lower cutoff
$q^{-1/3}$ in the definition of $\rho$ takes over. At that point
$S$ is small enough to delete all its internal edges.
Start a new step only when the current number of cycles exceeds
$q^{4/3}$. Between successive such steps $\rho$ decreases at least
geometrically, since \eqref{reduction} gives
$\rho_{\rm next}\le C\rho^{5/4}\le\rho/2$ for small enough initial
$\rho$. The constants are uniform once $h,L,\eta$ are fixed.
Including both preliminary deletions, the cost of one step is
$O(\rho^{1/4}q)$. The total over the geometric sequence is $o(q)$.

When at most $q^{4/3}$ cycles remain, run just the preliminary
deletions and the construction of $S$, with $\rho=q^{-1/3}$.
Then $s=O(\sqrt q)$. Remove every edge inside $S$.
For a graph on $s$ points with at most $M$ cycles the
two-path count and Cauchy--Schwarz give
\[
 e\le O(s^{3/2}+sM^{1/4}).
\]
Indeed the sum of off-diagonal codegrees is at most
$s^2+s\sqrt{8M}$ by \eqref{signedf}, and is at least
$(2e)^2/s-2e$ when $s>0$. Thus this last deletion costs
$O(q^{3/4}+q^{5/6})=o(q)$ and destroys all remaining cycles.
The estimates are valid throughout by a first-failure argument.
Before a putative first failure of either the edge lower bound
or the degree lower bound, the uniform estimates up to and including
that deletion cost $o(q)$ in total. This cannot exhaust the reserved
linear margin. This proves Theorem~\ref{thm:removal}.
\hfill$\square$

\section*{Scope of the formal proofs}
The Lean supplement addresses local steps under explicit incidence
hypotheses. In the namespace \texttt{Seven.Polar}, the declarations
\texttt{two\_equal} and \texttt{small\_equal} characterize equality
in the saving bounds for two and for three to six points, respectively.
For seven deleted points, \texttt{local\_seven} bounds
$\sigma_Q(U)+|T|-|D|$ by $15$ under the hypotheses on the attachment.
The proof passes through the cutting condition in \texttt{seven\_cuts}.

In the namespace \texttt{Seven.Plane}, \texttt{exact\_seven} and
\texttt{sharp\_six} give local bounds and constructions given a
plane with the stated polarity, for even $q\ge8$.
The declaration \texttt{six\_threshold} compares maxima for the
restriction and attachment models under its hypotheses. The reduction
from arbitrary graphs to those models, the full stability theorem
and the supersaturation theorem are proved in the text. They are
outside the scope of this Lean supplement.

After a local rebuild with Lean 4.37.0, we replayed all 27 project
modules with \texttt{leanchecker}. For the seven declarations listed
in \texttt{Audit.lean}, \texttt{\#print axioms} reported only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
None depends on \texttt{sorryAx}.

\section*{Authorship and tools}
Yeongjun Kim directed the research and takes responsibility for this work.
ChatGPT and Codex (OpenAI) contributed to the mathematical arguments,
computations, formalization and writing. Claude Code (Anthropic) contributed
to drafting, internal proof checks and revision. The text was written
primarily by AI tools.

\paragraph{Reproduction and licences.}
In the source archive, run \texttt{python3 -I reproduce.py} in
\texttt{anc/lean}. The script checks the file hashes and restores the
Lean sources in \texttt{project}. In that directory run
\texttt{lake exe cache get}, \texttt{lake build} and
\texttt{lake env lean Audit.lean}. The project pins Lean 4.37.0 and
the Mathlib revision. The article is licensed under CC BY 4.0 and
the accompanying Lean code under Apache 2.0.

\end{document}